\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Positive operators without invariant subspaces on the sequence spaces},pdfauthor={Tejasvi Singh Tomar}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\fQ}{\mathfrak{Q}}
\newcommand{\fU}{\mathfrak{U}}
\newcommand{\sA}{\mathsf{A}}
\newcommand{\sE}{\mathsf{E}}
\newcommand{\sF}{\mathsf{F}}
\newcommand{\sB}{\mathsf{B}}
\newcommand{\sV}{\mathsf{V}}
\newcommand{\su}{\mathsf{u}}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\var}{var}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\ran}{ran}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\title{Positive operators without invariant subspaces on the sequence spaces}
\author{Tejasvi Singh Tomar}
\date{}

\begin{document}
\begin{abstract}
We show that on each of the spaces $\ell^p$, $1\le p<\infty$, and $c_0$ there is a bounded operator whose matrix has strictly positive entries and whose only closed invariant subspaces are $\{0\}$ and the whole space. So the question of Abramovich, Aliprantis and Burkinshaw (1998) whether every positive operator on $\ell^p$ has a nontrivial closed invariant subspace has a negative answer for every $p\in[1,\infty)$; for $p=2$ this is due to Kmita and Lizama. The spectrum of the operator is $[0,1]$. For $1<p<\infty$ the operator is isometrically equivalent to the transition operator, on $L^p(m)$, of a Markov chain on a countable set with an infinite invariant measure $m$, and on $c_0$ it is the transition operator of a Markov chain. In the construction finite nonnegative matrices are extended step by step, and the norms of polynomials in these matrices are controlled by their total variation along paths of nonnegative matrices. This replaces the Hilbert space methods that are available for $p=2$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

An operator on one of the spaces $\ell^p$, $1\le p<\infty$, or $c_0$ is called positive if all entries of its matrix with respect to the standard basis are nonnegative. Abramovich, Aliprantis and Burkinshaw \cite{AAB93} proved that every positive quasinilpotent operator on $\ell^p$ has a nontrivial closed invariant subspace. In their survey \cite[Section~16, item~5.2]{AAB98} they stated the open problem whether every positive operator on $\ell^1$, or on $\ell^p$ with $p<\infty$, has such a subspace. For $p=2$ Kmita and Lizama \cite{KL26} constructed a positive operator that has none. We treat all $p$, and also $c_0$.

\begin{theorem}\label{thm:main}
Let $X$ be one of the spaces $\ell^p$, $1\le p<\infty$, or $c_0$. There is an infinite matrix with strictly positive entries that defines a bounded operator $T$ on $X$ such that $\{0\}$ and $X$ are the only closed subspaces of $X$ that are invariant under $T$. The spectrum of $T$ is $[0,1]$. If $X=\ell^p$ with $1<p<\infty$ or $X=c_0$, then $\|T\|=1$; for $X=\ell^1$ and for every $\varepsilon_*>0$ the matrix can be chosen such that $\|T\|\le1+\varepsilon_*$.
\end{theorem}

\begin{corollary}\label{cor:markov}
\begin{enumerate}[label=(\alph*)]
\item Let $1<p<\infty$. There are numbers $\mathsf P(i,j)>0$, $i,j\in\mathbb N$, with $\sum_j\mathsf P(i,j)=1$ for all $i$ and a measure $m$ on $\mathbb N$ with $0<m(\{i\})<\infty$ for all $i$ and $\sum_im(\{i\})\mathsf P(i,j)=m(\{j\})$ for all $j$ such that the operator
\[
(\mathsf Pf)(i)=\sum_{j}\mathsf P(i,j)f(j)
\]
is a contraction on $L^p(\mathbb N,m)$ with the spectrum $[0,1]$ whose only closed invariant subspaces are $\{0\}$ and $L^p(\mathbb N,m)$.
\item There are numbers $\mathsf P(i,j)>0$, $i,j\in\mathbb N$, with $\sum_j\mathsf P(i,j)=1$ for all $i$ such that the same formula defines an operator on $c_0(\mathbb N)$ that has the norm $1$ and the spectrum $[0,1]$ and whose only closed invariant subspaces are $\{0\}$ and $c_0(\mathbb N)$.
\end{enumerate}
\end{corollary}

So $\mathsf P$ is the transition operator of a Markov chain, and in~(a) $m$ is an invariant measure of this chain. The measure $m$ is infinite, because otherwise the constant functions would form an invariant subspace of $L^p(\mathbb N,m)$. Part~(a) has no analogue for $p=1$: the transition operator preserves the integral on $L^1(\mathbb N,m)$, and the functions with integral $0$ form a closed invariant subspace.

The matrix in Theorem~\ref{thm:main} depends on $X$. The scalars are complex. The results also hold for the real spaces, because $\mathcal N+i\mathcal N$ is a closed invariant subspace of the complex space if $\mathcal N$ is one of the real space.

\subsection*{Earlier work}
Operators without nontrivial closed invariant subspaces were first constructed by Enflo \cite{Enf87} and Read \cite{Rea84} on Banach spaces, and then by Read on $\ell^1$ \cite{Rea85} and on $c_0$ \cite{Rea89}. Recently such operators were found on $\ell^2$ \cite{A5} and on all spaces $\ell^p$, $1<p<\infty$ \cite{Kom26a,Lin26}. The work of Liu, Guo and Deng \cite{LGD26} contains one matrix that defines operators without such subspaces on all spaces $\ell^p$, $1\le p<\infty$, and on $c_0$; see also \cite{Tom26}. Positive operators without nontrivial closed invariant subspaces were constructed on $L^2[0,1]$ by Tradacete \cite{Tra26} and on $L^p[0,1]$ and other function spaces by Komorebi \cite{Kom26b}. These operators are quasinilpotent, so by \cite{AAB93} they have no counterparts on $\ell^p$. The operator of Kmita and Lizama on $\ell^2$ is a contraction with the spectrum $[0,1]$. As far as we know, Theorem~\ref{thm:main} is new for all $p\ne2$ and for $c_0$, and Corollary~\ref{cor:markov} is new for all $p$.

\subsection*{The proof}
As in \cite{KL26} the operator $T$ is a strong limit of positive matrices $B_n$ on finite-dimensional coordinate spaces $H_n$. Each $B_n$ has the eigenvalue $1$ with strictly positive eigenvectors $r_n$ and $l_n$ of $B_n$ and of its transpose, and $B_n$ is nilpotent on the kernel $E_n$ of the functional $l_n$. In the step from $n$ to $n+1$ a finite Markov chain with a distinguished state is used; it has the effect that the projections $r_nl_n$, where $l_nr_n=1$, tend to $0$ strongly, so that every vector of $X$ is a limit of vectors of the spaces $E_n$, and that $E_{n+1}$ contains a second copy of $E_n$. This part of the construction, the positivity of the matrices and the idea to separate the two copies by blocks of two different lengths are taken from \cite{KL26}; the blocks are due to Tradacete \cite{Tra26}. For $p=2$ the proof in \cite{KL26} uses Hilbert space methods in an essential way: unitary dilations, orthogonal copies and duality. They are replaced as follows.
\begin{itemize}
\item The norms of polynomials in $B_n$ are controlled at all later levels by the total variation of these polynomials along a path of positive matrices from $0$ to $B_n$ (Section~\ref{sec:paths}).
\item The Markov chain is replaced by a weighted chain with $L+1$ states, and for $c_0$ by the reversed chain (Section~\ref{sec:chain}); without the reversal one of the entries that have to be small would not be small. For $1<p<\infty$ the weights turn a contraction on $L^p$ of the stationary distribution into one on $\ell^p$. For $p=1$ a different weight is needed at one state: the adjoint of an operator on $\ell^1$ all of whose column sums are $1$ fixes a constant functional, so that the operator has an invariant hyperplane. For a similar reason we get only $\|T\|\le1+\varepsilon_*$ on $\ell^1$: if a finite nonnegative matrix with column sums at most $1$ fixes a strictly positive vector, then all its column sums are $1$.
\item The two copies of $E_n$ in $E_{n+1}$ and the way in which vectors are reached by polynomials in $T$ are those of the author's paper \cite{Tom26}, which develops the method of Liu and Guo \cite{LG26} and Liu, Guo and Deng \cite{LGD26} for the sequence spaces; their work starts from the construction in \cite{A5}. In this method a vector $g$ is written in many small portions in a long run of steps, by means of Lipschitz maps whose constants with respect to a second norm do not depend on the level. The second norm is given by a second system of coordinates, and the main new point is that all matrices are positive in both systems of coordinates (Section~\ref{sec:stages}).
\end{itemize}
The proof is self-contained. It does not depend on the manuscripts \cite{A5,KL26,Kom26a,Kom26b,LG26,LGa,LGD26,Lin26,Tom26,Tra26}, which have not been refereed.

\section{Paths and averages}\label{sec:paths}

\subsection{Norms}
We fix $p\in[1,\infty]$ and let $\frac1p+\frac1{p'}=1$. For a countable set $\Omega$ let $Y(\Omega)=\ell^p(\Omega)$ if $p<\infty$ and $Y(\Omega)=c_0(\Omega)$ if $p=\infty$, with the norm $\|\cdot\|$ of $\ell^p(\Omega)$; if $\Omega$ is finite, this is $\C^\Omega$. The norm of an operator $V$ between such spaces is denoted by $\|V\|$. A functional $f$ on $\C^\Omega$, $\Omega$ finite, is a row $(f_\omega)$; we write $fx=\sum_\omega f_\omega x_\omega$ and $\|f\|$ for its norm, which is the norm of $\ell^{p'}(\Omega)$. For $x\in\C^{\Omega}$ and a functional $f$ on $\C^{\Omega'}$ the operator $y\mapsto(fy)x$ is the product $xf$ of a column and a row, and $\|xf\|=\|x\|\|f\|$.

A vector, a functional or an operator is \emph{positive} if all its entries are $\ge0$, and \emph{strictly positive} if they are $>0$; $V\le V'$ means that $V'-V$ is positive. If the entries of $V$ have at most the moduli of the entries of $V'\ge0$, then $\|V\|\le\|V'\|$. We identify $\C^\Omega\otimes\C^K$ with $\C^{\Omega\times K}$, the space of families $z=(z_k)_{k\in K}$ in $\C^\Omega$. Then $\|V\otimes X\|\le\|V\|\|X\|$ and $\|x\otimes\xi\|=\|x\|\|\xi\|$. For a functional $f$ on $\C^K$ we have $(1\otimes f)z=\sum_kf_kz_k$ and $\|(1\otimes f)z\|\le\|f\|\|z\|$.

\subsection{Paths}
Let $E$ be a finite-dimensional normed space. A \emph{path} in $\cB(E)$ is a continuous map $F:[0,1]\to\cB(E)$ with $F(0)=0$ that is continuously differentiable on each interval of a finite partition of $[0,1]$. Let
\[
\var F=\int_0^1\|F'(s)\|\,ds .
\]
Then $\|F(s)\|\le\var F$. Products of paths are paths, and $\var(F\tilde F)\le\var F\,\var\tilde F$: if $v(s)=\int_0^s\|F'\|$ and $\tilde v(s)=\int_0^s\|\tilde F'\|$, then $\|(F\tilde F)'\|\le v'\tilde v+v\tilde v'=(v\tilde v)'$. If $q$ is a polynomial with $q(0)=0$, then $q(F):s\mapsto q(F(s))$ is a path. For $q(z)=\sum_jc_jz^j$ and $R\ge0$ let $[q]_R=\sum_{j\ge1}j|c_j|R^{j-1}$. Telescoping the powers gives
\begin{equation}\label{eq:lipq}
\begin{aligned}
\var\bigl(q(F)-q(\tilde F)\bigr)&\le[q]_R\var(F-\tilde F)&&\text{if }\var F,\var\tilde F\le R,\\
\|q(V)-q(\tilde V)\|&\le[q]_R\|V-\tilde V\|&&\text{if }\|V\|,\|\tilde V\|\le R .
\end{aligned}
\end{equation}
A set of polynomials is called \emph{bounded} if their degrees and their coefficients are bounded.

\subsection{Averages}
The next lemma replaces the use of unitary dilations in \cite{KL26}. For a partition $0=s_0<\dots<s_J=1$ let
\[
\theta_j(s)=\min\Bigl(1,\max\Bigl(0,\frac{s-s_{j-1}}{s_j-s_{j-1}}\Bigr)\Bigr)\qquad(1\le j\le J).
\]
For integers $1\le m_1<\dots<m_J$ let $\phi_j(X)=\frac1{m_j}\sum_{k=1}^{m_j}X^k$. If a path $F$ is affine on all intervals $[s_{j-1},s_j]$ and $F_j=F(s_j)-F(s_{j-1})$, then $F(s)=\sum_j\theta_j(s)F_j$, and for an operator $D$ on $\C^K$ we put
\begin{equation}\label{eq:FD}
F[D](s)=\sum_{j=1}^J\theta_j(s)\,F_j\otimes\phi_j(D).
\end{equation}

\begin{lemma}\label{lem:average}
Let $F$ be a piecewise affine path in $\cB(\C^\Omega)$, $\Omega$ finite, let $\fQ$ be a bounded set of polynomials that vanish at $0$, and let $\eta>0$. There are a partition $0=s_0<\dots<s_J=1$ such that $F$ is affine on all intervals $[s_{j-1},s_j]$, and integers $1\le m_1<\dots<m_J$ with the following property. If $K$ is a finite set, $1\le c\le2$, and $D$ is an operator on $\C^K$ with $\|D^k\|\le c$ for all $k\ge1$, then
\[
\var\bigl(q(F[D])\bigr)\le c\,\var\bigl(q(F)\bigr)+\eta\qquad(q\in\fQ).
\]
\end{lemma}

\begin{proof}
Let $v=\var F$. For every partition as in the lemma $\sum_j\|F_j\|=v$. Let $\Delta=\max_j\|F_j\|$, and put $m_0=0$. Let $s$ be in the interior of $[s_{j-1},s_j]$, $\theta=\theta_j(s)$ and $k\ge1$. We have $F(s)=\sum_{i<j}F_i+\theta F_j$ and $F'(s)=\theta_j'(s)F_j$. If we insert this into $(F^k)'=\sum_{a+b=k-1}F^aF'F^b$ and expand all products, we get a sum of words, that is, of products of $k$ operators among $F_1,\dots,F_{j-1},\theta F_j$, in which one factor $F$ is replaced by $\theta'_j(s)F_j$. In the same way $(F[D]^k)'(s)$ is the sum of the same words, where a word is tensored with the product of the corresponding operators $\phi_i(D)$. We compare $(F[D]^k)'(s)$ with $(F^k)'(s)\otimes\phi_j(D)$.

First consider the words that contain besides the distinguished factor $\theta_j'F_j$ another factor $\theta F_j$. With $u=\sum_{i<j}\|F_i\|$ and $u'=\theta\|F_j\|$ we have $u+u'\le v$, and the sum of the norms of these words is at most $k\,\theta_j'(s)\|F_j\|\bigl((u+u')^{k-1}-u^{k-1}\bigr)\le k(k-1)\theta_j'(s)\|F_j\|^2v^{k-2}$. Every product of operators $\phi_i(D)$ is a convex combination of operators $D^m$, $m\ge1$, and has norm at most $c$. So in both expressions these words contribute at most $2k(k-1)\theta_j'(s)\|F_j\|^2v^{k-2}$. In all other words the factors besides the distinguished one are among $F_1,\dots,F_{j-1}$, and the word is tensored with $Q\phi_j(D)$, where $Q$ is a product of $k-1$ operators $\phi_i(D)$, $i<j$, and hence a convex combination of operators $D^m$ with $0\le m\le(k-1)m_{j-1}$. For these $m$
\[
\|D^m\phi_j(D)-\phi_j(D)\|=\frac1{m_j}\Bigl\|\sum_{i=m_j+1}^{m_j+m}D^i-\sum_{i=1}^mD^i\Bigr\|\le\frac{4m}{m_j}\le4(k-1)\frac{m_{j-1}}{m_j}.
\]
The sum of the norms of these words is at most $k\theta_j'(s)\|F_j\|v^{k-1}$. Since $\int\theta_j'=1$, we obtain by summation over $j$
\[
\int_0^1\bigl\|(F[D]^k)'(s)-(F^k)'(s)\otimes\phi_{j(s)}(D)\bigr\|\,ds\le k(k-1)\Bigl(4\Delta v^{k-1}+4v^k\max_{j\ge1}\frac{m_{j-1}}{m_j}\Bigr),
\]
where $j(s)=j$ for $s_{j-1}<s<s_j$. If we choose first a sufficiently fine partition and then integers $m_1,m_2,\dots$ that increase sufficiently fast, it follows that
\[
\int_0^1\bigl\|q(F[D])'(s)-q(F)'(s)\otimes\phi_{j(s)}(D)\bigr\|\,ds\le\eta\qquad(q\in\fQ).
\]
Since $\|\phi_j(D)\|\le c$, this proves the lemma.
\end{proof}

\section{A weighted Markov chain}\label{sec:chain}

For $1<p<\infty$ and a strictly positive column $x$ let $x^{[p-1]}$ be the row with the entries $x_k^{p-1}$.
For an element $e$ of a finite set $K$ the corresponding unit vector of $\C^K$ is also denoted by $e$, and $e^*$ is the functional $x\mapsto x_e$.

\begin{lemma}\label{lem:chain}
Let $0<\varepsilon\le\frac14$ and $k_0\ge1$. There is an integer $L\ge1$ such that for every $N_0\ge1$ there are a finite set $K$, an element $e\in K$, positive operators $D$ and $C$ on $\C^K$, a strictly positive vector $r_K$ and a strictly positive functional $l_K$, a positive vector $a$ and a positive functional $b$, numbers $\alpha,\mu\in(0,1)$ and a decomposition $\C^K=\cK\oplus\cZ$ with the following properties.
\begin{enumerate}[label=(\alph*)]
\item $\|D^k\|\le1+\varepsilon$ for all $k\ge1$, $Dr_K=r_K$, $l_KD=l_K$, $l_Kr_K=1$ and $D^L=r_Kl_K$. Moreover, $\|r_K\|=1$, $\|l_K\|\le1+\varepsilon$ and $l_Ke\le\varepsilon$. If $p<\infty$, then $e^*r_K\le\varepsilon$; if $1<p<\infty$, then $l_K=r_K^{[p-1]}$; if $p=\infty$, then all entries of $r_K$ are $1$.
\item $Ce=0$, $e^*C=0$, $\alpha ee^*+C\le D$, $\|D-\alpha ee^*-C\|\le\varepsilon$ and $\alpha^{k_0}\ge1-\varepsilon$.
\item $Ca=\mu a$, $bC=\mu b$, $e^*a=0$, $be=0$, $ba=1$, $\|a\|=1$, $\|b\|\le1+\varepsilon$ and $\mu^{k_0}\ge1-\varepsilon$.
\item $e,a\in\cK$, the space $\cK$ is invariant under $D$ and $C$, the operators $D$ and $C$ and the functionals $e^*,b,l_K$ vanish on $\cZ$, and $\dim\cZ\ge N_0$. The spaces $\cK$ and $\cZ$ are spanned by vectors with real entries.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\varepsilon_1=\varepsilon/8$, and choose $\beta\in(0,\varepsilon_1]$ with $k_0\beta\le\varepsilon$ and, if $p<\infty$, $\beta\le\varepsilon_1^p$. Let $\alpha=1-\beta$. Then $\alpha^{k_0}\ge1-\varepsilon$. In the following $L$ is a large integer; the conditions on $L$ depend only on $p$, $\varepsilon$, $\beta$ and $k_0$.

\emph{The chain.} Let $K_0=\{0,1,\dots,L\}$, and define $D_0$ on $\C^{K_0}$ by
\[
(D_0x)(i)=\alpha x(i+1)+\beta x(0)\ \ (i<L),\qquad(D_0x)(L)=\alpha x(L)+\beta x(0).
\]
This is the transition operator of a chain that moves from $i$ to $i+1$ (from $L$ to $L$) with probability $\alpha$ and to $0$ with probability $\beta$. For $1\le k\le L$
\begin{equation}\label{eq:power}
(D_0^kx)(i)=\alpha^kx(\min(i+k,L))+\sum_{j=0}^{k-1}\beta\alpha^jx(j).
\end{equation}
For $k=1$ this is the definition. If~\eqref{eq:power} holds for $k<L$ and is applied to $D_0x$ in place of $x$, we get
\[
(D_0^{k+1}x)(i)=\alpha^k\bigl(\alpha x(\min(i+k+1,L))+\beta x(0)\bigr)+\sum_{j=0}^{k-1}\beta\alpha^j\bigl(\alpha x(j+1)+\beta x(0)\bigr),
\]
and since $\alpha^k+\beta\sum_{j<k}\alpha^j=1$, this is~\eqref{eq:power} for $k+1$. Let $\pi(j)=\beta\alpha^j$ for $j<L$ and $\pi(L)=\alpha^L$, regarded as a row, and let $\mathbf 1$ be the column with all entries $1$. Then $\pi\mathbf 1=1$, $D_0\mathbf 1=\mathbf 1$, and~\eqref{eq:power} for $k=L$ says that $D_0^L=\mathbf 1\pi$. Hence $D_0^k=\mathbf1\pi$ for $k\ge L$, and $\pi D_0=\pi$.

\emph{The weights.} Let first $p<\infty$. Let $h$ be a strictly positive function on $K_0$, and let $D_1=h^{-1}D_0h$, where $h$ also denotes the multiplication by $h$; so $D_1$ has the entries $D_0(i,j)h(j)/h(i)$. Let $r_1=1/h$ and $l_1=\pi h$. Then $D_1r_1=r_1$, $l_1D_1=l_1$, $l_1r_1=1$ and $D_1^L=r_1l_1$. Except for the entry $\alpha$ at the place $(L,L)$ the last row and the last column of $D_1$ have only the nonzero entries
\begin{equation}\label{eq:leak}
D_1(L,0)=\frac{\beta h(0)}{h(L)},\qquad D_1(L-1,L)=\frac{\alpha h(L)}{h(L-1)}.
\end{equation}
We choose $h$ such that for all large $L$
\begin{equation}\label{eq:want}
\begin{gathered}
\|D_1^k\|\le1+\varepsilon_1\ \ (k\ge1),\qquad(1+\varepsilon_1)^{-1}\le\|r_1\|\le1+\varepsilon_1,\qquad\|l_1\|\le1+\varepsilon_1,\\
r_1(L)\le2\varepsilon_1,\quad l_1(L)\le\varepsilon_1,\quad D_1(L,0)+D_1(L-1,L)\le4\varepsilon_1 .
\end{gathered}
\end{equation}
For the first condition it suffices to consider $1\le k\le L$, since $D_1^k=D_1^L$ for $k\ge L$.

\emph{The case $1<p<\infty$.} Let $h=\pi^{-1/p}$. By Jensen's inequality $|D_0^kx|^p\le D_0^k(|x|^p)$. So for $y=\pi^{1/p}x$ we have $\|D_1^ky\|^p=\sum_i\pi(i)|(D_0^kx)(i)|^p\le\pi D_0^k(|x|^p)=\pi(|x|^p)=\|y\|^p$ and $\|D_1^k\|\le1$. We have $r_1=\pi^{1/p}$ and $l_1=\pi^{1/p'}=r_1^{[p-1]}$, so both norms are $1$, and $r_1(L)=\alpha^{L/p}$ and $l_1(L)=\alpha^{L/p'}$ are small. The entries in~\eqref{eq:leak} are $\beta^{1-1/p}\alpha^{L/p}\le\alpha^{L/p}$ and $\alpha(\beta/\alpha)^{1/p}\le\beta^{1/p}\le\varepsilon_1$.

\emph{The case $p=1$.} Let $l_1(i)=1$ for $i<L$ and $l_1(L)=(1+\varepsilon_1\alpha^{-L})^{-1}$, and $h=l_1/\pi$. So $r_1=\pi/l_1$. The norm of $D_1^k$ is the maximum over $j$ of the column sums
\[
\sum_i\frac{\pi(i)}{l_1(i)}D_0^k(i,j)\frac{l_1(j)}{\pi(j)}=\frac{l_1(j)}{\pi(j)}\bigl(\pi(j)+\varepsilon_1D_0^k(L,j)\bigr),
\]
because $1/l_1$ differs from $1$ only at $L$, by $\varepsilon_1\alpha^{-L}$, and $\pi(L)=\alpha^L$. For $j<L$ we have $l_1(j)=1$ and $D_0^k(L,j)\le\beta\alpha^j=\pi(j)$ by~\eqref{eq:power}, and the sum is at most $1+\varepsilon_1$. For $j=L$ it is at most $l_1(L)\alpha^{-L}(\alpha^L+\varepsilon_1)=1$. Moreover, $\|r_1\|=\sum_i\pi(i)/l_1(i)=1+\varepsilon_1$, $\|l_1\|=1$, $r_1(L)=\alpha^L+\varepsilon_1$ and $l_1(L)\le\alpha^L/\varepsilon_1$. The entries in~\eqref{eq:leak} are $\pi(L)/l_1(L)=\alpha^L+\varepsilon_1$ and $\alpha\,l_1(L)\pi(L-1)/\pi(L)=\beta l_1(L)\le\beta$. Thus~\eqref{eq:want} holds for all $p<\infty$.

\emph{The case $p=\infty$.} In this case we use the reversed chain. Let $D_1(i,j)=\pi(j)D_0(j,i)/\pi(i)$, $r_1=\mathbf1$ and $l_1=\pi$. So $D_1$ is the transition operator of a chain that moves from $0$ to $j$ with probability $\pi(j)$, from $i$ to $i-1$ if $1\le i<L$, and from $L$ to $L$ with probability $\alpha$ and to $L-1$ with probability $\beta$. Since $\pi D_0=\pi$ and $D_0\mathbf1=\mathbf1$, we have $D_1r_1=r_1$, $l_1D_1=l_1$ and $l_1r_1=1$. All row sums of the operators $D_1^k$ are $1$, so $\|D_1^k\|=1$, and $\|r_1\|=\|l_1\|=1$. From $D_1^k(i,j)=\pi(j)D_0^k(j,i)/\pi(i)$ we get $D_1^L=\mathbf1\pi=r_1l_1$. The number $l_1(L)=\alpha^L$ is small for large $L$. Except for the entry $\alpha$ at the place $(L,L)$ the last row and the last column of $D_1$ have only the nonzero entries $D_1(L,L-1)=\beta\le\varepsilon_1$ and $D_1(0,L)=\alpha^L$.

\emph{The killed chain.} Let $C_1$ be the operator on $\C^{K_0}$ that has the same entries as $D_1$ at the places $(i,j)$ with $i,j<L$, and the entries $0$ in the last row and in the last column. Hence $\alpha\,e_Le_L^*+C_1\le D_1$, where $e_L$ is the unit vector that belongs to $L$. For large $L$ the norm of the difference is at most $4\varepsilon_1$: this follows from~\eqref{eq:want} if $p<\infty$, and if $p=\infty$, the difference has only the two nonzero entries $\beta$ and $\alpha^L$. Let $C_0$ be $D_0$ with the last row and the last column replaced by $0$. Then $C_1=h^{-1}C_0h$ if $p<\infty$, and $C_1(i,j)=\pi(j)C_0(j,i)/\pi(i)$ if $p=\infty$. The function
\[
\psi(\mu)=\mu-\alpha-\beta\bigl(1-(\alpha/\mu)^L\bigr)
\]
satisfies $\psi(1)=\beta\alpha^L>0$ and $\psi(1-L^{-2})=-L^{-2}+\beta\alpha^L(1-L^{-2})^{-L}<0$ for large $L$. So it has a zero $\mu\in(1-L^{-2},1)$, and $\mu>\alpha$ for large $L$. Let $x=\alpha/\mu\in(0,1)$. Define a column $a_0$ and a row $b_0$ by $a_0(i)=1-x^{L-i}$ and $b_0(i)=x^i$ for $i<L$ and $a_0(L)=b_0(L)=0$. Since $\beta(1-x^L)=\mu-\alpha$ and $\alpha x^{-1}=\mu$,
\begin{align*}
(C_0a_0)(i)&=\alpha(1-x^{L-i-1})+\beta(1-x^L)=\mu-\mu x^{L-i}=\mu a_0(i)&&(i<L),\\
(b_0C_0)(j)&=\alpha x^{j-1}=\mu b_0(j)&&(1\le j<L),\\
(b_0C_0)(0)&=\beta\frac{1-x^L}{1-x}=\frac{\mu-\alpha}{1-\alpha/\mu}=\mu ;
\end{align*}
for $i=L-1$ the first term in the first line is $0$, as it must be. Let $a_1=h^{-1}a_0$ and $b_1=b_0h$ if $p<\infty$, and $a_1(i)=\beta b_0(i)/\pi(i)$ and $b_1(i)=\beta^{-1}\pi(i)a_0(i)$ if $p=\infty$. Then $C_1a_1=\mu a_1$ and $b_1C_1=\mu b_1$, and
\[
b_1a_1=\sum_{i<L}x^i(1-x^{L-i})=\frac{1-x^L}{1-x}-Lx^L=:\Sigma .
\]
As $L\to\infty$, we have $\mu\to1$, $x\to\alpha$, $Lx^L\le L\alpha^L(1-L^{-2})^{-L}\to0$ and $\Sigma\to1/\beta$. Moreover $x^i=\alpha^i\mu^{-i}\le\mu^{-L}\pi(i)/\beta$ for $i<L$, and $\mu^{-L}\to1$. If $1<p<\infty$, then $a_1\le\pi^{1/p}$ and $b_1\le\mu^{-L}\beta^{-1}\pi^{1/p'}$. If $p=1$, then $a_1\le\pi$ on $\{0,\dots,L-1\}$ and $b_1\le\mu^{-L}\beta^{-1}$. If $p=\infty$, then $a_1\le\mu^{-L}$ and $b_1\le\beta^{-1}\pi$. So in all cases $\|a_1\|\|b_1\|\le\mu^{-L}/\beta$, and therefore $\|a_1\|\|b_1\|/\Sigma\le1+\varepsilon_1$ for large $L$. We also have $\mu^{k_0}\ge(1-L^{-2})^{k_0}\ge1-\varepsilon$ for large $L$. Now $L$ is fixed.

\emph{The additional dimensions.} Let $N_1\ge1$ with $L(N_1-1)\ge N_0$, let $\mathsf w\in\C^{N_1}$ be the column with the entries $N_1^{-1/p}$ and $\mathsf w^*$ the row with the entries $N_1^{-1/p'}$. So $\mathsf w^*\mathsf w=1$ and $\|\mathsf w\|=\|\mathsf w^*\|=1$. Let $K=\{e\}\cup(\{0,\dots,L-1\}\times\{1,\dots,N_1\})$. Define $\iota:\C^{K_0}\to\C^K$ and $\iota^\sharp:\C^K\to\C^{K_0}$ by
\[
(\iota x)_e=x(L),\quad(\iota x)_{(i,n)}=x(i)\mathsf w_n,\qquad(\iota^\sharp y)(L)=y_e,\quad(\iota^\sharp y)(i)=\sum_n\mathsf w^*_ny_{(i,n)}\ \ (i<L).
\]
Then $\iota^\sharp\iota=1$, $\iota$ is isometric, and $\|\iota^\sharp\|\le1$. Let $D=\iota D_1\iota^\sharp$, $C=\iota C_1\iota^\sharp$, $r_K=\iota r_1/\|r_1\|$, $l_K=\|r_1\|l_1\iota^\sharp$, $a=\iota a_1/\|a_1\|$, $b=\Sigma^{-1}\|a_1\|b_1\iota^\sharp$, $\cK=\ran\iota$ and $\cZ=\ker\iota^\sharp$. The spaces $\cK$ and $\cZ$ are spanned by vectors with real entries, because $\iota$ and $\iota^\sharp$ have real entries. Since $\iota e_L=e$ and $e_L^*\iota^\sharp=e^*$, all statements of the lemma follow from the corresponding statements for $\C^{K_0}$; for the norms of the functionals note that $\|f\iota^\sharp\|\le\|f\|$. For instance, $\|l_K\|\le(1+\varepsilon_1)^2\le1+\varepsilon$, $e^*r_K\le2\varepsilon_1(1+\varepsilon_1)\le\varepsilon$ if $p<\infty$, $l_Ke\le(1+\varepsilon_1)\varepsilon_1\le\varepsilon$ and $\dim\cZ=L(N_1-1)\ge N_0$. If $1<p<\infty$, then $\|r_1\|=1$, $l_1=r_1^{[p-1]}$ and $\mathsf w^*=\mathsf w^{[p-1]}$, and hence $l_K=r_K^{[p-1]}$. If $p=\infty$, all entries of $r_1$ and of $\mathsf w$ are $1$, and so are those of $r_K$.
\end{proof}

\begin{lemma}\label{lem:Rj}
Let $1\le m_1<\dots<m_J\le k_0$, and let $K,D,C,\dots$ be as in Lemma~\ref{lem:chain} for $\varepsilon$ and $k_0$. With $\phi_j$ as in Section~\ref{sec:paths} put
\[
c=\min_j\min(\phi_j(\alpha),\phi_j(\mu)),\qquad R_j=c\,ee^*+\frac c{\phi_j(\mu)}\phi_j(C).
\]
Then $1-\varepsilon\le c\le1$, $0\le R_j\le\phi_j(D)$, $R_je=ce$, $R_ja=ca$, $e^*R_j=ce^*$, $bR_j=cb$, $R_j\cK\subseteq\cK$, $R_j\cZ=0$,
\[
\|\phi_j(D)-R_j\|\le4k_0\varepsilon\qquad\text{and}\qquad\Bigl\|\phi_j(C)-\frac c{\phi_j(\mu)}\phi_j(C)\Bigr\|\le2\varepsilon .
\]
\end{lemma}

\begin{proof}
We have $\phi_j(\alpha)\ge\alpha^{k_0}\ge1-\varepsilon$ and $\phi_j(\mu)\ge1-\varepsilon$. Let $D_2=\alpha ee^*+C$. Then $D_2^k=\alpha^kee^*+C^k$, $0\le D_2^k\le D^k$ and $\|C^k\|\le\|D_2^k\|\le\|D^k\|\le1+\varepsilon$. So $R_j\le\phi_j(\alpha)ee^*+\phi_j(C)=\phi_j(D_2)\le\phi_j(D)$. The statements about $e,a,e^*,b,\cK,\cZ$ are clear. From $D^k-D_2^k=\sum_{i<k}D^i(D-D_2)D_2^{k-1-i}$ we get $\|\phi_j(D)-\phi_j(D_2)\|\le k_0(1+\varepsilon)^2\varepsilon\le2k_0\varepsilon$. Since $1-c/\phi_j(\mu)\le1-c\le\varepsilon$, the last inequality of the lemma holds. The operator $\phi_j(D_2)-R_j$ is the direct sum of $\phi_j(\alpha)-c\in[0,\varepsilon]$ on $\C e$ and of the operator in the last inequality, and its norm is at most $2\varepsilon$.
\end{proof}

\section{Stages}\label{sec:stages}

\subsection{Definition}
\begin{definition}\label{def:stage}
A \emph{stage} $\cS=(\Omega,F,r,l,G)$ consists of a finite set $\Omega$, a piecewise affine path $F$ in $\cB(H)$, $H=\C^\Omega$, a vector $r\in H$, a functional $l$ on $H$ and an invertible operator $G$ on $H$ with real entries, with the following properties. Put $F^G(s)=GF(s)G^{-1}$.
\begin{enumerate}[label=(S\arabic*)]
\item\label{S1} $r$, $l$, $Gr$ and $lG^{-1}$ are strictly positive, $lr=1$, and there is a function $\lambda:[0,1]\to\R$ with $F(s)r=\lambda(s)r$, $lF(s)=\lambda(s)l$ and $\lambda(1)=1$. If $p=\infty$, all entries of $r$ and of $Gr$ are $1$.
\item\label{S2} All entries of $F(s)$ and of $F^G(s)$ are nondecreasing functions of $s$, and $F(1)$ is strictly positive.
\item\label{S3} Let $E=\ker l$, $d=\dim E\ge1$ and $t(s)=F(s)|_E$, which is an operator on $E$. There is a basis $f_1,\dots,f_d$ of $E$ such that $t(s)f_i\in\spn\{f_{i+1},\dots,f_d\}$ for all $i$ and $s$, and for $i<d$ the coefficient of $f_{i+1}$ in $t(1)f_i$ is not $0$.
\end{enumerate}
\end{definition}

Let $\cS$ be a stage. We use the notation of the definition. Since $F(0)=0$, the entries of $F(s)$ and $F^G(s)$ are nonnegative, and $\lambda$ is nondecreasing with $\lambda(0)=0$, because $r$ is strictly positive. Let $P=rl$, the projection of $H$ onto $\C r$ with the kernel $E$. By~\ref{S3} $t(s)^d=0$ for all $s$, and
\begin{equation}\label{eq:range}
t(1)^kE=\spn\{f_i:i>k\}\qquad(0\le k\le d).
\end{equation}
The operator $t(1)$ and the space $E$ are real, that is, $E$ is spanned by vectors with real entries, and $t(1)$ maps such vectors to such vectors. So the spaces in~\eqref{eq:range} are spanned by real vectors. Property~\ref{S3} depends only on these spaces. Therefore we can and do choose the vectors $f_i$ real. The operator $t(1)$ is nilpotent and cyclic, that is, $f_1,t(1)f_1,\dots,t(1)^{d-1}f_1$ is a basis of $E$. For polynomials $q$ with $q(0)=0$ we have
\begin{equation}\label{eq:split}
q(F(s))=q(\lambda(s))P+q(t(s))(1-P).
\end{equation}
For an operator $V$ on $H$ let $\|V\|_G=\|GVG^{-1}\|$, and for a path $\tilde F$ in $\cB(H)$ let $\var_G\tilde F=\var(G\tilde FG^{-1})$. In particular $\|P\|_G=\|Gr\|\|lG^{-1}\|$. If $V$ is an operator on $E$, then $V(1-P)$ is an operator on $H$. Let $\cP_d$ be the space of all polynomials $q\in z^2\C[z]$ of degree less than $d$, and let $|q|$ be the sum of the moduli of the coefficients of $q$; $\cP_d=0$ if $d\le2$.

\subsection{Extensions}
We now construct from a given stage a new one. In this section a prime marks the objects that belong to the new stage; it does not denote a derivative. The new space consists of a family of copies of $H$, and two systems of coordinates on it are used for the following purpose, see Lemma~\ref{lem:copies}(c). Every $x\in E$ is the sum of a first copy $J_0x$ and a second copy $J_1x$, see~\eqref{eq:J}. For $v_0,v_1\in E$ the distance of $v=J_0v_0+J_1v_1$ from $v_1$ is $\kappa\|G(v_0-v_1)\|$ in the first system; so the first copy can be changed at a small cost if $\kappa$ is small. In the second system the norm of $v$ is the $\ell^p$-norm of the pair $(\varrho\|Gv_0\|,\|Gv_1\|)$, as if the two copies had disjoint supports, with the weight $\varrho$ for the first one. This is the norm for which the Lipschitz constants in Section~\ref{sec:write} do not depend on the level. For $p<\infty$ the numbers $\kappa$ and $\varrho$ will be small. For $c_0$ we take $\kappa=\varrho=1$; these two numbers need not be small there, because the changes at different levels have disjoint supports and their sup norms do not add up. Since the new coordinates are built from those given by $G$, the paths have to be positive in both systems; this is the condition on $F^G$ in~\ref{S2}. Let $\kappa>0$, $0<\varrho\le1$ and $0<\varepsilon\le\frac14$. In addition to the stage $\cS$ let a finite set $K$ with an element $e$ be given, and a vector $a\in\C^K$ and a functional $b$ on $\C^K$ with
\begin{equation}\label{eq:ab}
\|a\|=1,\quad\|b\|\le1+\varepsilon,\quad ba=1,\quad e^*a=0,\quad be=0 .
\end{equation}
Let $\Omega'=\Omega\times K$. We identify $H\otimes\C^K$, the space of the families $z=(z_k)_{k\in K}$ in $H$, with $H'=\C^{\Omega'}$ by means of the bijection that maps $z$ to the family
\begin{equation}\label{eq:coord}
\bigl(z_e;(Gz_k)_{k\ne e}\bigr).
\end{equation}
So $\|z\|$ is the norm of this family, and the entries of operators on $H'$ refer to these coordinates. We regard $H$ as a subspace of $H'$ by identifying $x\in H$ with $x\otimes e$. The coordinates of $x\otimes e$ are $(x;0)$; so we regard $\Omega=\Omega\times\{e\}$ as a subset of $\Omega'$, and $z\mapsto z_e$ is the coordinate projection of $H'$ onto $H$. A second system of coordinates is given by
\begin{equation}\label{eq:G'}
G'=(GP)\otimes1+(G(1-P))\otimes\sA,\qquad\sA=1+\varrho\,ae^*+\bigl(\tfrac\varrho\kappa-1\bigr)ab ,
\end{equation}
where the values of $G'$ are families in $\C^\Omega$ indexed by $K$, that is, elements of $\C^{\Omega'}$. Here $G'z$ is expressed by the components $z_k$ of $z$ and not by the coordinates~\eqref{eq:coord}. We have
\begin{equation}\label{eq:A}
\sA e=e+\varrho a,\quad\sA a=\tfrac\varrho\kappa a,\quad\sA=1\text{ on }\ker e^*\cap\ker b,\quad e^*\sA=e^*,\quad b\sA=\varrho e^*+\tfrac\varrho\kappa b ,
\end{equation}
and $\sA$ is invertible with $\sA^{-1}=1-\kappa ae^*+(\frac\kappa\varrho-1)ab$. For $z\in H'$ let
\begin{equation}\label{eq:x01}
x_1(z)=(1-P)z_e,\qquad x_0(z)=x_1(z)+\tfrac1\kappa(1-P)(1\otimes b)z ,
\end{equation}
and for $x\in E$ let
\begin{equation}\label{eq:J}
J_0x=\kappa x\otimes a,\qquad J_1x=x\otimes(e-\kappa a).
\end{equation}
So $x_0,x_1$ are linear maps of $H'$ to $E$, $J_0,J_1$ are linear maps of $E$ to $E\otimes\C^K$, $x_0J_0=x_1J_1=1$, $x_0J_1=x_1J_0=0$, and $x=J_0x+J_1x$ for $x\in E\subseteq H'$. We call $J_0x$ and $J_1x$ the first and the second copy of $x$. Finally let
\begin{equation}\label{eq:members}
z_1=z_e,\qquad z_0=\varrho^{-1}G^{-1}(1\otimes b)G'z\qquad(z\in H').
\end{equation}
These elements of $H$ are called the \emph{members} of $z$ with the numbers $1$ and $0$. They must not be confused with the components $z_k$, $k\in K$; the elements of the sets $K$ that we use are never denoted by $0$ or $1$.

\begin{lemma}\label{lem:copies}
Let $r'=r\otimes r_K$ with a vector $r_K\in\C^K$, let $l'$ be a functional on $H'$ with $l'r'=1$, and let $P'=r'l'$.
\begin{enumerate}[label=(\alph*)]
\item $(1-P)z_\nu=x_\nu(z)=x_\nu((1-P')z)$ for $z\in H'$ and $\nu=0,1$.
\item $\|G'z\|\ge(1+\varepsilon)^{-1}\bigl\|\bigl(\varrho\|Gz_0\|,\|Gz_1\|\bigr)\bigr\|_p$ for $z\in H'$.
\item Let $v_0,v_1\in E$ and $v=J_0v_0+J_1v_1$. The members of $v$ are $v_0$ and $v_1$, and $\|G'v\|=\|(\varrho\|Gv_0\|,\|Gv_1\|)\|_p$. The vector $v-v_1$, where $v_1\in E\subseteq H'$, is supported in $\Omega'\setminus\Omega$ and has the norm $\kappa\|G(v_0-v_1)\|$. For $x\in E$ both members of $x\in H'$ are equal to $x$.
\item $\kappa\|G(x_0(z)-x_1(z))\|\le(1+\varepsilon)\|1-P\|_G\|z-z_e\|$ for $z\in H'$; here $z-z_e$ is the part of $z$ that is supported in $\Omega'\setminus\Omega$.
\item If $\|G\|,\|G^{-1}\|\le\gamma$, $\gamma\ge1$, and $\|P\|_G\le2$, then $\|G'\|,\|G'^{-1}\|\le20\gamma\bigl(1+\kappa+\frac\varrho\kappa+\frac\kappa\varrho\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By~\eqref{eq:A} the component of $G'z$ with the index $e$ is $GPz_e+G(1-P)z_e=Gz_e$, and
\[
(1\otimes b)G'z=GP(1\otimes b)z+G(1-P)\bigl(\varrho z_e+\tfrac\varrho\kappa(1\otimes b)z\bigr).
\]
So $z_0=\varrho^{-1}P(1\otimes b)z+x_0(z)$, and $(1-P)z_0=x_0(z)$. Since $(1-P)r=0$, both $x_\nu$ vanish on $r'$. This proves~(a). Let $u$ be the family $G'z$ without its component with the index $e$. Since $be=0$, we have $\varrho\|Gz_0\|\le\|b\|\|u\|\le(1+\varepsilon)\|u\|$, and~(b) follows because $\|G'z\|=\|(\|u\|,\|Gz_e\|)\|_p$.

(c) We have $v=v_1\otimes e+\kappa(v_0-v_1)\otimes a$. So the members of $v$ are $x_0(v)=v_0$ and $x_1(v)=v_1$, by (a) and its proof, because $P(1\otimes b)v=0$. By~\eqref{eq:A} $G'v=Gv_1\otimes(e+\varrho a)+\kappa G(v_0-v_1)\otimes\frac\varrho\kappa a=Gv_1\otimes e+\varrho Gv_0\otimes a$, and since $e$ and $a$ have disjoint supports and $\|a\|=1$, this gives the norm of $G'v$. The coordinates~\eqref{eq:coord} of $v-v_1=\kappa(v_0-v_1)\otimes a$ are $0$ for the index $e$ and $\kappa a_kG(v_0-v_1)$ for $k\ne e$.

(d) By~\eqref{eq:x01} and since $be=0$, $\kappa G(x_0(z)-x_1(z))=G(1-P)G^{-1}\sum_{k\ne e}b_kGz_k$.

(e) The norm of the family $(Gz_k)_{k\in K}$ is at most $\gamma\|z\|$, and $\|z\|$ is at most $\gamma$ times the norm of this family. Moreover, $G'z=\bigl(GPG^{-1}\otimes1+(1-GPG^{-1})\otimes\sA\bigr)(Gz_k)_k$, and the inverse of the first factor has $\sA^{-1}$ in place of $\sA$. Since $\|ae^*\|=1$ and $\|ab\|\le2$, we have $\|\sA\|\le5+2\frac\varrho\kappa$ and $\|\sA^{-1}\|\le3+\kappa+2\frac\kappa\varrho$. So the norms in question are at most $\gamma(2+3\cdot(5+2\frac\varrho\kappa))$ and $\gamma(2+3\cdot(3+\kappa+2\frac\kappa\varrho))$.
\end{proof}

\begin{proposition}\label{prop:step}
Let $\cS=(\Omega,F,r,l,G)$ be a stage, $\kappa>0$, $0<\varrho\le1$, $0<\varepsilon\le\frac14$ and $\delta>0$, and let $\fQ$ be a bounded set of polynomials that vanish at $0$. There are a finite set $K$, an element $e\in K$, a positive vector $a$ and a positive functional $b$ with~\eqref{eq:ab}, and a stage $\cS'=(\Omega',F',r',l',G')$ with $\Omega'=\Omega\times K$, $H'=\C^{\Omega'}$ and $G'$ as above such that the following holds, where $E',t',d',P'$ belong to $\cS'$.
\begin{enumerate}[label=(\alph*)]
\item\label{st1} $r'=r\otimes r_K$ and $l'=l\otimes l_K$, that is, $l'z=\sum_k(l_K)_k\,lz_k$, with a strictly positive vector $r_K$ and a strictly positive functional $l_K$ on $\C^K$, and $l_K=r_K^{[p-1]}$ if $1<p<\infty$. Moreover $E\otimes\C^K\subseteq E'$, and in particular $E\subseteq E'$. We have
\[
\|P'\|_{G'}\le(1+\varepsilon)\|P\|_G,\qquad\|P'\|\le\|P'\|_{G'}+\varepsilon,\qquad\|P'x\|\le\varepsilon\|x\|\ \ (x\in H).
\]
\item\label{st2} For $q\in\fQ$ and for $q=z$ we have $\var_{G'}q(F')\le(1+\varepsilon)\var_Gq(F)+\varepsilon$, and there is an operator $X_q$ on $\C^{\Omega'\setminus\Omega}$ with
\[
\|X_q\|\le(1+\varepsilon)\var_Gq(F)+\varepsilon\qquad\text{and}\qquad\bigl\|q(F'(1))-q(F(1))\oplus X_q\bigr\|\le\varepsilon,
\]
where the direct sum refers to $H'=\C^\Omega\oplus\C^{\Omega'\setminus\Omega}$.
\item\label{st3} There is a linear map $\Lambda:\cP_d\times\cP_d\to\cP_{d'}$ and a function $\psi:[0,1]\to[0,\infty)$ with $\int_0^1\psi\le\delta$ such that for all $q_0,q_1\in\cP_d$ the derivative of the path
\[
s\longmapsto\Lambda[q_0,q_1](t'(s))(1-P')-\sum_{\nu=0,1}J_\nu\,q_\nu\bigl(t(\hat s)\bigr)x_\nu,\qquad\hat s=\max(0,2s-1),
\]
in $\cB(H')$ has, except at finitely many points, both for $\|\cdot\|$ and for $\|\cdot\|_{G'}$ the norm at most $\psi(s)\max(|q_0|,|q_1|)$.
\item\label{st4} There is an integer $k_1\ge1$ such that $x_0(z)=0$ for all $z\in t'(1)^{k_1}E'$, and $J_1E\subseteq t'(1)^{2k_1}E'$.
\end{enumerate}
\end{proposition}

\subsection{Proof of Proposition~\ref{prop:step}}
\emph{The choices.} We may assume that $z\in\fQ$. Apply Lemma~\ref{lem:average} to the path $F^G$, to $\fQ$ and to $\eta=\varepsilon/8$. This gives a partition $(s_j)$ and integers $m_1<\dots<m_J$. Let $k_0=m_J$, and let $\varepsilon_2\in(0,\varepsilon/8]$ be a small number that will be chosen below, depending only on $\cS$, $\fQ$, $\varepsilon$ and the numbers $s_j$ and $m_j$. We apply Lemma~\ref{lem:chain} with $\varepsilon_2$ and $k_0$ in place of $\varepsilon$ and $k_0$. This gives $L$; the number $N_0$ will be chosen later. The order of the choices in this proof is: the $s_j$ and $m_j$; $\varepsilon_2$; $L$; $N_0$, which fixes $K,D,C,r_K,l_K,a,b$; $\tau$; $\varsigma_0$, $\varsigma_1$ and $\upsilon$. All statements before the choice of $N_0$ hold for every $N_0$. Then $K,e,D,C,r_K,l_K,a,b,\cK,\cZ$ are given by the lemma, and $c$ and $R_j$ by Lemma~\ref{lem:Rj}. So~\eqref{eq:ab} holds, and
\begin{equation}\label{eq:close}
\|\phi_j(D)-R_j\|\le4k_0\varepsilon_2 .
\end{equation}
Let $r'=r\otimes r_K$ and $l'=l\otimes l_K$, that is, $l'z=\sum_k(l_K)_k\,lz_k$. So $l'r'=1$.

\emph{A path on $H\otimes\C^K$.} Let $F_j=F(s_j)-F(s_{j-1})$ and $\lambda_j=\lambda(s_j)-\lambda(s_{j-1})\ge0$. Since $F_jr=\lambda_jr$ and $lF_j=\lambda_jl$, we have $F_j=\lambda_jP+F_j^\circ$ with $F_j^\circ=F_j(1-P)=(1-P)F_j(1-P)$. Let
\begin{equation}\label{eq:F0}
\sF_0(s)=\sum_{j=1}^J\theta_j(s)\bigl(\lambda_jP\otimes\phi_j(D)+F_j^\circ\otimes R_j\bigr)
=\sum_{j=1}^J\theta_j(s)\bigl(\lambda_jP\otimes(\phi_j(D)-R_j)+F_j\otimes R_j\bigr).
\end{equation}
Then $\sF_0(s)r'=\lambda(s)r'$ and $l'\sF_0(s)=\lambda(s)l'$.

\emph{Positivity.} We show that the entries of $\sF_0(s)$ are nondecreasing functions of $s$ in both systems of coordinates. It suffices to show that the summands of the second sum in~\eqref{eq:F0} without the factors $\theta_j$ are positive. In the coordinates~\eqref{eq:coord} the block with the index $(k,k')\in K\times K$ of an operator $V\otimes X$ is $X_{kk'}G_kVG_{k'}^{-1}$ with $G_e=1$ and $G_k=G$ for $k\ne e$. For $V=P$ and $X=\phi_j(D)-R_j\ge0$ it is $X_{kk'}(G_kr)(lG_{k'}^{-1})\ge0$ by~\ref{S1}. For $V=F_j$ and $X=R_j$ the blocks with exactly one of the indices $k,k'$ equal to $e$ vanish, because $R_je=ce$ and $e^*R_j=ce^*$; the block with the index $(e,e)$ is $cF_j\ge0$, and the other blocks are $(R_j)_{kk'}GF_jG^{-1}\ge0$ by~\ref{S2}. In the second system of coordinates we have $G'(P\otimes X)G'^{-1}=GPG^{-1}\otimes X$ for all $X$ and $G'(F^\circ_j\otimes R_j)G'^{-1}=GF_j^\circ G^{-1}\otimes\sA R_j\sA^{-1}$. Since $e^*R_j=ce^*$, $bR_j=cb$ and $R_ja=ca$, the operators $\sA$ and $R_j$ commute. So the summand becomes
\[
\lambda_jGPG^{-1}\otimes(\phi_j(D)-R_j)+GF_jG^{-1}\otimes R_j\ge0 ,
\]
since $GPG^{-1}=(Gr)(lG^{-1})\ge0$. For later use we note that
\begin{equation}\label{eq:F0G}
G'\sF_0(s)G'^{-1}=F^G[D](s)-\sum_j\theta_j(s)\,GF_j^\circ G^{-1}\otimes(\phi_j(D)-R_j)
\end{equation}
in the notation of~\eqref{eq:FD}.

The vector $r'$ and the functional $l'$ are strictly positive in both systems of coordinates: the coordinates of $r'$ are $r\,(r_K)_e$ and $Gr\,(r_K)_k$, $k\ne e$, and $G'r'=Gr\otimes r_K$, and all these numbers are $1$ if $p=\infty$; the entries of $l'$ are those of $l\,(l_K)_e$ and $lG^{-1}(l_K)_k$, $k\ne e$, and $l'G'^{-1}=lG^{-1}\otimes l_K$, because $l'$ vanishes on $E\otimes\C^K$.

For a number $\tau\in(0,\frac14]$ let
\begin{equation}\label{eq:Ftau}
\sF(s)=(1-\tau)\sF_0(\hat s)+\tau sP',\qquad P'=r'l' .
\end{equation}
So $\sF(s)r'=\lambda'(s)r'$ and $l'\sF(s)=\lambda'(s)l'$ with $\lambda'(s)=(1-\tau)\lambda(\hat s)+\tau s$, and $\lambda'(1)=1$. All entries of $\sF$ have, in both systems of coordinates and on all intervals on which $\sF$ is affine, a slope that is at least $\tau$ times the smallest entry of $P'$ in the coordinates~\eqref{eq:coord} and of $G'P'G'^{-1}$. We denote this positive number by $\mathfrak g$.

\emph{The space $E'=\ker l'$.} The functional $l'$ vanishes on $E\otimes\C^K$, and $l'(r\otimes\xi)=l_K\xi$. So $E'=(r\otimes\ker l_K)\oplus(E\otimes\C^K)$. It is invariant under $\sF(s)$; let $t^\circ(s)=\sF(s)|_{E'}=(1-\tau)\sF_0(\hat s)|_{E'}$. Let $\cW=\cK\cap\ker e^*\cap\ker b$. Then $\cK=\C e\oplus\C a\oplus\cW$, and $\C^K=\C e\oplus\C a\oplus\cW\oplus\cZ$, where $l_K$ vanishes on $\cZ$. Hence
\begin{equation}\label{eq:decomp}
E'=J_0E\oplus J_1E\oplus\cM\oplus(H\otimes\cZ),\qquad\cM=r\otimes(\ker l_K\cap\cK)\oplus(E\otimes\cW).
\end{equation}
All four summands are invariant under $t^\circ(s)$. On $E$ we have $F_j^\circ=F_j$ and $\sum_j\theta_j(s)F_j|_E=t(s)$. Since $R_je=ce$ and $R_ja=ca$,
\begin{equation}\label{eq:tcircJ}
t^\circ(s)J_\nu=J_\nu A(s),\qquad A(s)=\mathsf c\,t(\hat s),\quad\mathsf c=(1-\tau)c\in(0,1],\qquad\nu=0,1 .
\end{equation}
On $H\otimes\cZ$ the operator $t^\circ(s)$ is $0$. On $r\otimes(\ker l_K\cap\cK)$ it acts as $1\otimes(1-\tau)\sum_j\theta_j(\hat s)\lambda_j\phi_j(D)$, a polynomial in $D$ without constant term, and $D^L=r_Kl_K$ vanishes on $\ker l_K$. The space $\cW$ is invariant under $R_j$ by Lemma~\ref{lem:Rj}, and on $E\otimes\cW$ the operator $t^\circ(s)$ is a linear combination of the operators $F_j|_E\otimes R_j$, where the $F_j|_E=t(s_j)-t(s_{j-1})$ are strictly triangular with respect to the basis $f_1,\dots,f_d$. Therefore there is a basis of $\cM$ with respect to which all operators $t^\circ(s)|_{\cM}$ are strictly triangular, and
\begin{equation}\label{eq:nilM}
(t^\circ(s)|_{\cM})^{m}=0\quad\text{for }m\ge\max(L,d),\ 0\le s\le1 .
\end{equation}

\emph{Companion operators.} The following operators are due to Tradacete \cite[Lemma~2.1]{Tra26}; that two lengths can be used to distinguish two copies is due to Kmita and Lizama \cite[Section~6]{KL26}. For $n\ge2$, $\varsigma>0$ and an operator $A$ on $E$ with $A^d=0$ define $\sB=\sB_{n,\varsigma}(A)$ on $E^n$ by
\[
\sB(\xi_0,\dots,\xi_{n-1})=(A\xi_0+\varsigma A\xi_{n-1},\varsigma\xi_0,\dots,\varsigma\xi_{n-2}).
\]
Let $\hat A=\diag(A,\dots,A)$, and let $\pi_i:E^n\to E$ be the projections, $0\le i<n$. Then $\pi_0\sB=A\pi_0+\varsigma A\pi_{n-1}$ and $\pi_i\sB=\varsigma\pi_{i-1}$ for $i\ge1$. So $\pi_i\sB^i=\varsigma^i\pi_0$ and $\pi_{n-1}\sB^{n-1-i}=\varsigma^{n-1-i}\pi_i$, and
\[
\pi_i\sB^n=\varsigma^i\pi_0\sB^{n-i}=\varsigma^iA\pi_0\sB^{n-1-i}+\varsigma^{i+1}A\pi_{n-1}\sB^{n-1-i}=A\pi_i\sB^{n-1}+\varsigma^nA\pi_i .
\]
Hence $\sB^n=\hat A(\sB^{n-1}+\varsigma^n)$. Since $\hat A$ and $\sB$ commute and $\hat A^d=0$, we get $\sB^{nd}=0$ and
\begin{equation}\label{eq:companion}
h_{n,\varsigma}(\sB)=\hat A,\qquad h_{n,\varsigma}(z)=\varsigma^{-n}z^n\sum_{j=0}^{nd}(-\varsigma^{-n}z^{n-1})^j .
\end{equation}
The polynomial $h_{n,\varsigma}$ does not depend on $A$. It is divisible by $z^n$.

Let $n_0=\max(L,d,2)$ and $n_1=n_0d+1$. We choose $N_0$, the lower bound for $\dim\cZ$, so large that $\dim(H\otimes\cZ)\ge(n_0-1)d+(n_1-1)d+n_0d$. Then $H\otimes\cZ=\cZ_0\oplus\cZ_1\oplus\cZ_2$ with $\dim\cZ_\nu=(n_\nu-1)d$ for $\nu=0,1$ and $\dim\cZ_2\ge n_0d$, and there are linear bijections $\hat J_\nu:E^{n_\nu}\to J_\nu E\oplus\cZ_\nu$ with $\hat J_\nu(x,0,\dots,0)=J_\nu x$ that map the vectors $(0,\xi_1,\dots,\xi_{n_\nu-1})$ onto $\cZ_\nu$. In this proof all subspaces, linear bijections and bases are chosen real, that is, with respect to vectors in $H\otimes\C^K$ all of whose components have real entries. This is possible, since the $f_i$ are real and since the spaces $\cK$, $\cZ$, $\cW$ and $\cM$ are spanned by real vectors. The operators $G$ and $G'$ are real, too. So all operators on $E'$ and $H'$ that are constructed below have real entries in both systems of coordinates. Let $\varsigma_0,\varsigma_1>0$. For $\nu=0,1$ define a piecewise affine function with values in $\cB(E^{n_\nu})$ by
\[
\sB_\nu(s)=2s\,\sB_{n_\nu,\varsigma_\nu}(0)\ \ (0\le s\le\tfrac12),\qquad\sB_\nu(s)=\sB_{n_\nu,\varsigma_\nu}(A(s))\ \ (\tfrac12\le s\le1);
\]
the two formulas agree for $s=\frac12$, since $A(s)=0$ for $s\le\frac12$. Let $\su(s)$ be the operator on $E'$ that acts as $\hat J_\nu\sB_\nu(s)\hat J_\nu^{-1}$ on $J_\nu E\oplus\cZ_\nu$, as $t^\circ(s)$ on $\cM$ and as $0$ on $\cZ_2$. We measure the size of a path in $\cB(E')$ by the supremum of the norm of its derivative; the choice of the norm on $E'$ is irrelevant for the following statements about smallness. As $\varsigma_0,\varsigma_1\to0$ the size of $\su-t^\circ$ tends to $0$, since the difference is $\varsigma_\nu$ times a fixed path on $J_\nu E\oplus\cZ_\nu$.

Let $h_\nu=h_{n_\nu,\varsigma_\nu}$ and $g_\nu(z)=zh_\nu(z)$. We claim that for every $\zeta>0$, for all sufficiently small $\varsigma_0$, and then for all sufficiently small $\varsigma_1$, depending on $\varsigma_0$, the paths
\begin{equation}\label{eq:select}
g_\nu(\su(s))-J_\nu A(s)^2x_\nu|_{E'}\qquad(\nu=0,1)
\end{equation}
have at most the size $\zeta$. On $J_\nu E\oplus\cZ_\nu$ the operator $g_\nu(\su(s))$ corresponds to $\sB_\nu(s)\hat A(s)$, where $\hat A(s)=\diag(A(s),\dots,A(s))$; for $s\ge\frac12$ this is~\eqref{eq:companion}, and for $s\le\frac12$ both sides vanish because $\sB_{n_\nu,\varsigma_\nu}(0)^{n_\nu}=0$. So on this space~\eqref{eq:select} corresponds to $(\sB_\nu(s)-\diag(A(s),0,\dots,0))\hat A(s)$, and its size is at most a constant times $\varsigma_\nu$. On $\cM$ the operator $g_\nu(\su(s))$ vanishes by~\eqref{eq:nilM}, since $n_\nu\ge\max(L,d)$, and on $\cZ_2$ it is $0$. On $J_0E\oplus\cZ_0$ we have $g_1(\su(s))=0$, since $\sB_0(s)^{n_0d}=0$ and $n_1>n_0d$. Now let $\varsigma_0$ be fixed. Then $g_0$ is fixed, $g_0(\diag(A(s),0,\dots,0))=0$ because $n_0\ge d$, and as $\varsigma_1\to0$ the size of $\sB_1(s)-\diag(A(s),0,\dots,0)$ tends to $0$. So the size of $g_0(\su(s))$ on $J_1E\oplus\cZ_1$ tends to $0$, too. This proves the claim, because $x_\nu$ vanishes on $J_{1-\nu}E$, $\cM$ and $H\otimes\cZ$.

\emph{The new stage.} We order a basis of $E'$ as follows. First come the vectors $\hat J_0(0,\dots,f_i,\dots,0)$ with $f_i$ at the place with the number $j$, $1\le i\le d$, $0\le j<n_0$, in the lexicographic order of the pairs $(i,j)$; then a basis of $\cZ_2$; then a basis of $\cM$ with respect to which the $t^\circ(s)|_\cM$ are strictly triangular; and finally the vectors $\hat J_1(0,\dots,f_i,\dots,0)$, $1\le i\le d$, $0\le j<n_1$, again in the lexicographic order. Let $f'_1,\dots,f'_{d'}$ be this basis. All operators $\su(s)$ are strictly triangular, that is, $\su(s)f'_i\in\spn\{f'_{i+1},\dots,f'_{d'}\}$: the operator $\sB_\nu(s)$ moves the vector $f_i$ at the place $j$ to a multiple of $f_i$ at the place $j+1$ if $j<n_\nu-1$, and all other terms contain $A(s)$, which increases $i$. Let $\sV f'_i=f'_{i+1}$ for $i<d'$ and $\sV f'_{d'}=0$. For $\upsilon>0$ let
\begin{equation}\label{eq:newF}
t'(s)=\su(s)+\upsilon s\sV,\qquad F'(s)=\lambda'(s)P'+t'(s)(1-P').
\end{equation}
Except for finitely many $\upsilon$ the coefficients of $f'_{i+1}$ in $t'(1)f'_i$ are not $0$. So~\ref{S3} holds for $\cS'=(\Omega',F',r',l',G')$, and $F'(s)r'=\lambda'(s)r'$ and $l'F'(s)=\lambda'(s)l'$. The operator $G'$ is invertible and real, because $G$, $P$, $a$ and $b$ are real, and~\ref{S1} has been verified. By~\eqref{eq:Ftau} $F'(s)-\sF(s)=(t'(s)-t^\circ(s))(1-P')$. If $\varsigma_0,\varsigma_1$ and $\upsilon$ are small enough, the slopes of all entries of this difference have modulus at most $\mathfrak g/2$ in both systems of coordinates. Then all entries of $F'$ and of $G'F'G'^{-1}$ have slopes at least $\mathfrak g/2$, and~\ref{S2} holds. So $\cS'$ is a stage.

\emph{Part~\ref{st4}.} By~\eqref{eq:range} for $\cS'$ the space $t'(1)^kE'$ is spanned by the $f'_i$ with $i>k$. Let $k_1=n_0d$. So $t'(1)^{k_1}E'=\cZ_2\oplus\cM\oplus J_1E\oplus\cZ_1$, and $x_0$ vanishes on this space. The space $J_1E$ is contained in the span of the last $n_1d$ basis vectors, and these have indices greater than $n_0d+\dim\cZ_2\ge2k_1$.

\emph{Part~\ref{st3}.} For $q_\nu\in\cP_d$ write $q_\nu(z)=z^2\ell_\nu(z)$, and let
\[
\Lambda^0[q_0,q_1](z)=\mathsf c^{-2}\sum_{\nu=0,1}g_\nu(z)\,\ell_\nu(z/\mathsf c).
\]
This polynomial is divisible by $z^2$. Let $\Lambda[q_0,q_1]\in\cP_{d'}$ be its remainder modulo $z^{d'}$; it has the same values at $t'(s)$, since $t'(s)^{d'}=0$. We compare $\Lambda^0[q_0,q_1](\su(s))$ with
\[
\sum_\nu\mathsf c^{-2}J_\nu A(s)^2x_\nu\,\ell_\nu(t^\circ(s)/\mathsf c)=\sum_\nu\mathsf c^{-2}J_\nu A(s)^2\ell_\nu(A(s)/\mathsf c)x_\nu=\sum_\nu J_\nu\,q_\nu(t(\hat s))x_\nu .
\]
Here we used that $x_\nu t^\circ(s)=A(s)x_\nu$ on $E'$, by~\eqref{eq:tcircJ} and since the summands in~\eqref{eq:decomp} are invariant. If $\varsigma_0$ is small and $\varsigma_1$ is small depending on $\varsigma_0$, the paths~\eqref{eq:select} and the function $\su-t^\circ$ are small, together with their derivatives, uniformly in $s$. So for each of the finitely many pairs $(q_0,q_1)$ that consist of a monomial $z^i$, $2\le i<d$, and of $0$, the derivative of the difference is uniformly small. When $\varsigma_0,\varsigma_1$, and hence $\Lambda^0$, are fixed, we choose $\upsilon$ so small that the replacement of $\su(s)$ by $t'(s)$ changes the derivative of $\Lambda^0[q_0,q_1](\su(s))$ by a small amount for these pairs. Since the difference in~\ref{st3} depends linearly on $(q_0,q_1)$, we can take for $\psi$ the sum of the norms of the derivatives for these pairs, for both norms, and $\int\psi\le\delta$ if all parameters are small enough. Here the operators on $E'$ are extended to $H'$ by composing them with $1-P'$, and $x_\nu(1-P')=x_\nu$ by Lemma~\ref{lem:copies}(a).

\emph{Part~\ref{st1}.} We have $\|P'\|_{G'}=\|G'r'\|\|l'G'^{-1}\|=\|Gr\|\|r_K\|\|lG^{-1}\|\|l_K\|\le(1+\varepsilon_2)\|P\|_G$. In the coordinates~\eqref{eq:coord} the norm of $r'$ is at most $\|Gr\|\|r_K\|+\|r\|(r_K)_e\le\|Gr\|+\varepsilon_2\|r\|$ if $p<\infty$, and it is $1=\|Gr\|$ if $p=\infty$; the norm of $l'$ is at most $(1+\varepsilon_2)\|lG^{-1}\|+\varepsilon_2\|l\|$. Moreover $\|P'\|_{G'}=\|P\|_G\|l_K\|\ge\|P\|_G$, since $l_Kr_K=1$ and $\|r_K\|=1$. For $x\in H$ we have $P'x=(l_K)_e(lx)r'$. So the inequalities in~\ref{st1} hold if $\varepsilon_2$ is small enough. The other statements have been shown above.

\emph{Part~\ref{st2}.} In the following $O(\varepsilon_2)$ denotes operators and paths whose norm or variation is at most $\varepsilon_2$ times a number that depends only on $\cS$, $\fQ$, the $s_j$ and the $m_j$, and not on $K$. By~\eqref{eq:F0G} and~\eqref{eq:close} $G'\sF_0G'^{-1}=F^G[D]+O(\varepsilon_2)$. By Lemma~\ref{lem:average}, applied with the constant $1+\varepsilon_2$, and by~\eqref{eq:lipq} we get
\[
\var_{G'}q(\sF_0)\le(1+\varepsilon_2)\var_Gq(F)+\tfrac\varepsilon8+O(\varepsilon_2)\qquad(q\in\fQ),
\]
since the variation of $F^G[D]$ is at most $2\var F^G$. In the coordinates~\eqref{eq:coord} the norm of $V\otimes X$ is at most $4\max(\|V\|,\|GV\|,\|VG^{-1}\|,\|GVG^{-1}\|)\|X\|$. By the second expression in~\eqref{eq:F0}, by~\eqref{eq:close} and by the last inequality in Lemma~\ref{lem:Rj}
\[
\sF_0(1)=F(1)\oplus\Bigl(\sum_jF_j^G\otimes\phi_j(C)\Bigr)+O(\varepsilon_2)=F(1)\oplus F^G[C](1)+O(\varepsilon_2),\qquad F_j^G=GF_jG^{-1},
\]
where the first summand of the direct sum acts on $\C^\Omega$, and the operators $C$ and $\phi_j(C)$ are regarded as operators on $\C^{K\setminus\{e\}}$. Let $X_q=q(F^G[C](1))$. Since $\|C^k\|\le\|D^k\|\le1+\varepsilon_2$, Lemma~\ref{lem:average} gives $\|X_q\|\le\var q(F^G[C])\le(1+\varepsilon_2)\var_Gq(F)+\varepsilon/8$, and by~\eqref{eq:lipq} $\|q(\sF_0(1))-q(F(1))\oplus X_q\|=O(\varepsilon_2)$. Now we choose $\varepsilon_2$ so small that all these terms $O(\varepsilon_2)$ are at most $\varepsilon/8$ and such that~\ref{st1} holds. Next we choose $\tau$ and then $\varsigma_0,\varsigma_1,\upsilon$ so small that the path $s\mapsto F'(s)-\sF_0(\hat s)$ has a sufficiently small variation for both norms. The change of the parameter from $s$ to $\hat s$ does not change variations, and $\hat s=1$ for $s=1$. So~\ref{st2} follows from~\eqref{eq:lipq}. This completes the proof of Proposition~\ref{prop:step}.\qed

\section{The operator}\label{sec:operator}

\subsection{The parameters}\label{ss:param}
The steps from one stage to the next are arranged in \emph{runs}. The parameters $\kappa_n>0$ and $\varrho_n\in(0,1]$ of the step $n\to n+1$ are constant during a run. Together with them we define numbers $C_n,\gamma_n\ge1$. Let $C_0=\gamma_0=1$. The first run starts at the level $0$. If a run starts at the level $n$, let
\begin{equation}\label{eq:param}
\begin{aligned}
\kappa&=\frac{2^{-n}}{C_n},&\varrho&=\frac{2^{-n}\kappa}{\gamma_nC_n},&M&=\lceil\varrho^{-p}\rceil&&\text{if }p<\infty,\\
\kappa&=1,&\varrho&=1,&M&=2^n&&\text{if }p=\infty .
\end{aligned}
\end{equation}
Then $\kappa_m=\kappa$ and $\varrho_m=\varrho$ for $n\le m<n+M$, and the next run starts at the level $n+M$. For all $m\ge0$ let $C_{m+1}=C_m(1+\varrho_m^p)^{1/p}$ if $p<\infty$, $C_{m+1}=1$ if $p=\infty$, and $\gamma_{m+1}=20\gamma_m\bigl(1+\kappa_m+\frac{\varrho_m}{\kappa_m}+\frac{\kappa_m}{\varrho_m}\bigr)$. So all these numbers are known in advance. If $p<\infty$ and a run with the parameters $\kappa,\varrho,M$ starts at the level $n$, then
\begin{equation}\label{eq:run}
\varrho^{-p}\le M\le2\varrho^{-p},\qquad(1+\varrho^p)^M\le e^2,\qquad C_m\le e^2C_n\ \ (n\le m\le n+M).
\end{equation}

\subsection{The recursion}\label{ss:rec}
Let $\varepsilon_*\in(0,1]$ be given. We construct stages $\cS_n=(\Omega_n,F_n,r_n,l_n,G_n)$, $n\ge0$. The objects that belong to $\cS_n$ carry the index $n$: $H_n=\C^{\Omega_n}$, $E_n$, $d_n$, $P_n$, $t_n$, $\lambda_n$. Let
\[
\Omega_0=\{1,2\},\quad r_0=\binom11,\quad l_0=(\tfrac12,\tfrac12),\quad G_0=1,\quad F_0(s)=sP_0,\quad P_0=r_0l_0 .
\]
This is a stage with $d_0=1$ and $t_0=0$, and $\|P_0\|=2^{1/p}\cdot\frac12\cdot2^{1/p'}=1$, $\var F_0=1$. When $\cS_n$ is known, finite sets $\fU_n$ of bounded maps from $H_n$ to $\cP_{d_n}$ are defined in Section~\ref{sec:write}. Moreover a bounded set $\fQ_n$ of polynomials that vanish at $0$ is defined, with $\fQ_n\supseteq\fQ_{n-1}$ and $z\in\fQ_n$; it consists of $\fQ_{n-1}$ and of finitely many bounded sets, which are described in Subsection~\ref{ss:poly} and in Section~\ref{sec:end}. Let $\mathfrak m_n>0$ be the smallest entry of $F_n(1)$. We choose $\varepsilon_n>0$ such that
\begin{equation}\label{eq:eps}
\varepsilon_n\le2^{-n-4}\varepsilon_*,\quad\varepsilon_n\le\tfrac12\varepsilon_{n-1}\ (n\ge1),\quad\varepsilon_n\le\tfrac14\min_{j\le n}\mathfrak m_j,\quad2\varepsilon_n[q]_2\le2^{-n}\ (q\in\fQ_n),
\end{equation}
and a number $\delta_n>0$, for which a condition will be given in~\eqref{eq:delta}. The order of the choices is: when $\cS_n$ is known, the maps $V_{n-1}$ in Lemma~\ref{lem:V} are chosen, and this determines $\fU_n$; then the polynomials $\tilde q$ in Subsection~\ref{ss:poly} and $q_\zeta$ in Section~\ref{sec:end}, and this determines $\fQ_n$; then $\varepsilon_n$, then $\delta_n$, and then $\cS_{n+1}$. Then $\cS_{n+1}$ is the stage $\cS'$ of Proposition~\ref{prop:step} for $\cS=\cS_n$, $\kappa_n$, $\varrho_n$, $\varepsilon_n$, $\delta_n$ and $\fQ_n$. The objects $K,e,a,b,x_0,x_1,J_0,J_1,\Lambda,k_1$ of this step carry the index $n$ when this is necessary. So $\Omega_0\subseteq\Omega_1\subseteq\cdots$, $H_0\subseteq H_1\subseteq\cdots$, $E_0\subseteq E_1\subseteq\cdots$. Let $\Omega=\bigcup_n\Omega_n$, a countable infinite set, and $Y=Y(\Omega)$. For $y\in Y$ let $y_n\in H_n$ be the restriction of $y$ to $\Omega_n$, extended by $0$. The union of the spaces $H_n$ is dense in $Y$, and $y_n\to y$.

If $1<p<\infty$, we impose one more condition on the numbers $\varepsilon_n$; it is used only for Corollary~\ref{cor:markov}. By Proposition~\ref{prop:step}\ref{st1} and~\eqref{eq:coord} the restriction of $r_{n+1}$ to $\Omega_n$ is a positive multiple of $r_n$. So there is a unique function $h:\Omega\to(0,\infty)$ that is $1$ on $\Omega_0$ and whose restriction to $\Omega_n$ is a multiple of $r_n$ for every $n$. Let $h_n\in H_n$ be this restriction, extended by $0$. It is known when $\cS_n$ is known, and we require that, in addition to the upper bounds for $\varepsilon_n$ given above,
\begin{equation}\label{eq:epsh}
\varepsilon_n(1+\|h_n\|)^p\le2^{-n}\qquad(n\ge0).
\end{equation}
If $p=\infty$, let $h=1$ on $\Omega$ and $h_n=r_n$; this is the restriction of $h$ to $\Omega_n$, extended by $0$.

By Proposition~\ref{prop:step}\ref{st1}, \ref{st2} and Lemma~\ref{lem:copies}(e) we have for all $n$
\begin{equation}\label{eq:bounds}
\begin{gathered}
\|P_n\|_{G_n}\le2,\quad\|1-P_n\|_{G_n}\le3,\quad\|P_n\|\le3,\\
\var_{G_n}F_n\le2,\quad\|F_n(1)\|\le2,\quad\|G_n\|,\|G_n^{-1}\|\le\gamma_n .
\end{gathered}
\end{equation}
Indeed, $\sum_j\varepsilon_j\le\varepsilon_*/8$ and $\prod_j(1+\varepsilon_j)\le e^{\varepsilon_*/8}\le e^{1/8}$. So $\|P_n\|_{G_n}\le e^{1/8}$ and $\var_{G_n}F_n\le e^{\varepsilon_*/8}(1+\varepsilon_*/8)\le1+\varepsilon_*/3$, and by Proposition~\ref{prop:step}\ref{st2} for $q=z$ $\|F_{n+1}(1)\|\le\max(\|F_n(1)\|,1+\varepsilon_*/3)+\varepsilon_n$, since the norm of a direct sum is the maximum of the norms and since $(1+\varepsilon_n)\var_{G_n}F_n+\varepsilon_n$, which bounds $\|X_q\|$ for $q=z$, is at most $1+\varepsilon_*/3$ by the same estimate. Hence $\|F_n(1)\|\le1+\varepsilon_*/3+\sum_j\varepsilon_j\le1+\varepsilon_*$. In the same way, for $q\in\fQ_n$ and $m\ge n$
\begin{equation}\label{eq:varm}
\var_{G_m}q(F_m)\le2\var_{G_n}q(F_n)+4\varepsilon_n .
\end{equation}

\begin{lemma}\label{lem:T}
\begin{enumerate}[label=(\alph*)]
\item There is a bounded operator $T$ on $Y$ with $\|T\|\le1+\varepsilon_*\le2$ and $\|Tx-F_n(1)x\|\le2\varepsilon_n\|x\|$ for $x\in H_n$, $n\ge0$. Its matrix is strictly positive. If $p>1$, then $\|T\|\le1$.
\item For $q\in\fQ_n$ and $x\in H_n$ we have $\|q(T)x-q(F_n(1))x\|\le2^{-n}\|x\|$.
\item For $q\in\fQ_n$ and $u\in Y$ supported in $\Omega\setminus\Omega_n$ we have $\|q(T)u\|\le\bigl(3\var_{G_n}q(F_n)+2^{-n}\bigr)\|u\|$.
\item $P_ny_n\to0$ for all $y\in Y$. The union of the spaces $E_n$ is dense in $Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Proposition~\ref{prop:step}\ref{st2} for $q=z$ we have $\|F_{m+1}(1)x-F_m(1)x\|\le\varepsilon_m\|x\|$ for $x\in H_m$. So for $x\in H_n$ the sequence $(F_m(1)x)_{m\ge n}$ converges, and the distance of its limit from $F_n(1)x$ is at most $\sum_{m\ge n}\varepsilon_m\|x\|\le2\varepsilon_n\|x\|$. Since $\|F_m(1)\|\le1+\varepsilon_*$, the limit defines a bounded operator $T$ on $Y$ with $\|T\|\le1+\varepsilon_*$. For $\omega,\omega'\in\Omega_n$ the entry of $T$ at the place $(\omega,\omega')$ is at least $\mathfrak m_n-2\varepsilon_n>0$. If $p=\infty$, the positive matrix $F_n(1)$ fixes $r_n$, whose entries are all $1$. So its row sums are $1$, $\|F_n(1)\|=1$ for all $n$, and $\|T\|\le1$. Let $1<p<\infty$. We show by induction that $l_n=\frac12r_n^{[p-1]}$ and $l_nG_n^{-1}=\frac12(G_nr_n)^{[p-1]}$. This is clear for $n=0$. By Proposition~\ref{prop:step}\ref{st1} the coordinates of $r_{n+1}$ and the entries of $l_{n+1}$ are, in both systems of coordinates, products of those of $r_n$ or $G_nr_n$ and of $l_n$ or $l_nG_n^{-1}$ with those of $r_K$ and $l_K=r_K^{[p-1]}$. So the claim for $n$ implies the claim for $n+1$. Now let $B=F_n(1)$, which is positive, $r=r_n$ and $l=l_n$. By H\"older's inequality, $Br=r$ and $lB=l$
\[
\sum_\omega\Bigl|\sum_{\omega'}B_{\omega\omega'}x_{\omega'}\Bigr|^p\le\sum_\omega r_\omega^{p-1}\sum_{\omega'}B_{\omega\omega'}r_{\omega'}^{1-p}|x_{\omega'}|^p=\sum_{\omega'}2(lB)_{\omega'}r_{\omega'}^{1-p}|x_{\omega'}|^p=\|x\|^p .
\]
So $\|F_n(1)\|\le1$ for all $n$, and $\|T\|\le1$.

(b) $F_n(1)$ maps $H_n$ into $H_n$. So $T^jx-F_n(1)^jx=\sum_{i<j}T^i(T-F_n(1))F_n(1)^{j-1-i}x$ has at most the norm $j2^{j-1}2\varepsilon_n\|x\|$, and the claim follows from the last condition in~\eqref{eq:eps}.

(c) For $m>n$ let $\mathfrak n_m$ be the norm of the restriction of $q(F_m(1))$ to the space of all $u\in H_m$ that are supported in $\Omega_m\setminus\Omega_n$. Proposition~\ref{prop:step}\ref{st2} for the step $m\to m+1$, where $q\in\fQ_m$, shows that $\mathfrak n_{m+1}\le\max(\mathfrak n_m,\|X_q\|)+\varepsilon_m$ for $m>n$ and $\mathfrak n_{n+1}\le\|X_q\|+\varepsilon_n$, because a direct sum of operators is applied to the two parts of $u$ in $\Omega_m$ and in $\Omega_{m+1}\setminus\Omega_m$ separately. Here $\|X_q\|\le(1+\varepsilon_m)\var_{G_m}q(F_m)+\varepsilon_m\le3\var_{G_n}q(F_n)+6\varepsilon_n$ by~\eqref{eq:varm}. So $\mathfrak n_m\le3\var_{G_n}q(F_n)+8\varepsilon_n$ for all $m>n$. If $u$ is finitely supported, then $q(F_m(1))u\to q(T)u$, since $F_m(1)$, extended by $0$, converges strongly to $T$ and the norms are bounded. Such $u$ are dense in the space of all $u\in Y$ supported in $\Omega\setminus\Omega_n$, and $8\varepsilon_n\le2^{-n}$.

(d) If $x\in H_n$ and $m>n$, then $x\in H_{m-1}$ and $\|P_mx\|\le\varepsilon_{m-1}\|x\|$ by Proposition~\ref{prop:step}\ref{st1}. Since $\|P_m\|\le3$ and $\bigcup H_n$ is dense, $P_my_m\to0$ for all $y\in Y$. As $y_m-P_my_m\in E_m$, the second statement follows.
\end{proof}

\begin{lemma}\label{lem:h}
Let $T_{\omega\omega'}$ be the entries of the matrix of $T$. If $1<p\le\infty$, then $\sum_{\omega'\in\Omega}T_{\omega\omega'}h(\omega')=h(\omega)$ for all $\omega\in\Omega$. If $1<p<\infty$, then also $\sum_{\omega\in\Omega}h(\omega)^{p-1}T_{\omega\omega'}=h(\omega')^{p-1}$ for all $\omega'\in\Omega$.
\end{lemma}

\begin{proof}
Since $h_n$ is a multiple of $r_n$, we have $F_n(1)h_n=h_n$. By Lemma~\ref{lem:T}(a) $\|Th_n-h_n\|\le2\varepsilon_n\|h_n\|\le2^{1-n}$; for $p<\infty$ see~\eqref{eq:epsh}, and for $p=\infty$ we have $\|h_n\|=1$. So for $\omega\in\Omega_n$ the sum of the numbers $T_{\omega\omega'}h(\omega')$ over $\omega'\in\Omega_n$, which is $(Th_n)_\omega$, differs from $h(\omega)$ by at most $2^{1-n}$. All terms are positive, and the first equality follows for $n\to\infty$. Now let $p<\infty$. It was shown in the proof of Lemma~\ref{lem:T}(a) that $l_n=\frac12r_n^{[p-1]}$. So $h_n^{[p-1]}$, the functional on $H_n$ with the entries $h(\omega)^{p-1}$, is a multiple of $l_n$, and $h_n^{[p-1]}F_n(1)=h_n^{[p-1]}$. Its norm is $\|h_n\|^{p-1}$, since $(p-1)p'=p$. We extend it by $0$ to a functional on $Y$ and apply it to $Tx-F_n(1)x$, where $x$ is the unit vector that belongs to $\omega'\in\Omega_n$. So the sum of the numbers $h(\omega)^{p-1}T_{\omega\omega'}$ over $\omega\in\Omega_n$ differs from $h(\omega')^{p-1}$ by at most $2\varepsilon_n\|h_n\|^{p-1}\le2^{1-n}$, and the second equality follows for $n\to\infty$.
\end{proof}

\section{Writing a vector in small portions}\label{sec:write}

This section follows \cite[Section~8]{Tom26}, which develops the method of \cite{LG26,LGD26}. The plan is as follows. Let $y\in Y\setminus\{0\}$, and let $g$ be a vector of one of the spaces $E_n$. We want to show that $g$ belongs to the closed invariant subspace that is generated by $y$. For this purpose we construct maps $\Psi_m:H_m\to E_m$ such that $\Psi_m(y_m)$ is approximately of the form $q(T)y$ with a polynomial $q$, and such that $\Psi_m(y_m)$ is the part of $g$ that has been written up to the level $m$. In each of the $M$ steps of a run about the portion $\frac1Mg$ is added, and all other changes are small or have disjoint supports. A portion can be added at the level $m$ if the member of $y_{m+1}$ with the number $0$ is not too small, because by Proposition~\ref{prop:step}\ref{st4} the second copy of $g$ can be reached from every vector $z$ with $x_0(z)\ne0$. For $p<\infty$ the length $M$ of a run is about $\varrho^{-p}$, for the following reason. In the second norm $|\cdot|_{m+1}$, which is defined in Subsection~\ref{ss:second} together with the words used below, the member with the number $0$ has only the weight $\varrho$, so in a single step the dependence on it costs a Lipschitz constant of the order $1/\varrho$. In the $M$ steps of a run these dependences concern members that belong to different words, and the $p$-th power of the resulting constant is of the order $1/(M\varrho^p)$. So $M$ must be at least of the order $\varrho^{-p}$, and it cannot be much larger, because $(1+\varrho^p)^M$ has to stay bounded. Moreover, $\varrho$ is small in comparison with $\kappa$, so that a portion can be added at almost all of the $M$ levels. The case $p=\infty$ stands for $c_0$ throughout.

\subsection{The second norms}\label{ss:second}
For $z\in H_n$ let $|z|_n=\|G_nz\|/C_n$. Then
\begin{equation}\label{eq:compare}
(\gamma_nC_n)^{-1}\|z\|\le|z|_n\le\gamma_n\|z\|\qquad(z\in H_n).
\end{equation}
For $p<\infty$ let $\omega_m(0)=\varrho_m^p/(1+\varrho_m^p)$ and $\omega_m(1)=1/(1+\varrho_m^p)$. If $p=\infty$, sums of the form $(\sum_\nu\omega_m(\nu)|\cdot|^p)^{1/p}$ are to be read as $\max_\nu|\cdot|$; note that $\varrho_m=1$ in this case. For $z\in H_{m+1}$ let $z_0,z_1\in H_m$ be the members of $z$. Lemma~\ref{lem:copies} and~\eqref{eq:bounds} give
\begin{gather}
|z|_{m+1}\ge(1+\varepsilon_m)^{-1}\Bigl(\sum_{\nu=0,1}\omega_m(\nu)|z_\nu|_m^p\Bigr)^{1/p}\qquad(z\in H_{m+1}),\label{eq:mean}\\
\begin{aligned}
|J_0v_0+J_1v_1|_{m+1}&=\Bigl(\sum_\nu\omega_m(\nu)|v_\nu|_m^p\Bigr)^{1/p},\\
\|J_0v_0+J_1v_1-v_1\|&=\kappa_mC_m|v_0-v_1|_m
\end{aligned}\qquad(v_0,v_1\in E_m),\label{eq:pure}\\
\kappa_mC_m|x_0(z)-x_1(z)|_m\le4\|z-z_1\|\qquad(z\in H_{m+1}).\label{eq:diff}
\end{gather}
For $x\in E_m$ both members of $x\in E_{m+1}$ are $x$. So $|x|_{m+1}=|x|_m$ for $x\in E_m$, and we write $|g|$ for this number if $g$ is an element of some $E_j$.

For $l\le m$, $z\in H_m$ and a word $w=(w_{m-1},\dots,w_l)\in\{0,1\}^{m-l}$ let $z_w\in H_l$ be defined recursively: $z_\emptyset=z$, and $z_{(w_{m-1},\dots,w_l)}$ is the member with the number $w_l$ of $z_{(w_{m-1},\dots,w_{l+1})}\in H_{l+1}$. The map $z\mapsto z_w$ is linear. Let $\omega(w)=\prod_j\omega_j(w_j)$. From~\eqref{eq:mean} and $\prod_j(1+\varepsilon_j)\le2$ we get
\begin{equation}\label{eq:words}
\Bigl(\sum_{w\in\{0,1\}^{m-l}}\omega(w)|z_w|_l^p\Bigr)^{1/p}\le2|z|_m\qquad(z\in H_m).
\end{equation}
Lemma~\ref{lem:copies}(a) and induction give
\begin{equation}\label{eq:Epart}
(1-P_l)z_w=(1-P_l)\bigl((1-P_m)z\bigr)_w\qquad(z\in H_m,\ w\in\{0,1\}^{m-l}),
\end{equation}
since $(1-P_l)z_{(w_{m-1},w')}=(1-P_l)\bigl((1-P_{m-1})z_{w_{m-1}}\bigr)_{w'}=(1-P_l)\bigl(x_{w_{m-1}}(z)\bigr)_{w'}$ and $x_\nu(z)=x_\nu((1-P_m)z)$.

\subsection{Tasks}
A map $U$ from $H_m$ to a finite-dimensional normed space is called \emph{admissible} if $U(z)=U((1-P_m)z)$ for all $z\in H_m$ and if its restriction to $E_m$ is a Lipschitz map with compact support. So $U$ is bounded and Lipschitz.

For every $j\ge0$ we fix a basis of $E_j$. Let a run with the parameters $\kappa,\varrho,M$ start at the level $n$. A \emph{task} of this run is a pair $(g,\mathsf r)$, where $g$ belongs to one of the fixed bases of $E_0,\dots,E_n$ and $\mathsf r\in\{1,\frac12,\dots,\frac1{n+1}\}$. For a task let
\[
\vartheta_m(z)=\bigl|(1-P_n)z_{(1,\dots,1)}\bigr|_n,\qquad\sigma_m(z)=\min\bigl(1,\max\bigl(0,\tfrac2{\mathsf r}\vartheta_m(z)-1\bigr)\bigr)
\]
for $n\le m\le n+M$ and $z\in H_m$, where the word $(1,\dots,1)$ has the length $m-n$, and
\begin{equation}\label{eq:portion}
\Gamma_m(z)=\frac1M\,\sigma_m(z_0)\,J_1g\in E_{m+1}\quad(n\le m<n+M,\ z\in H_{m+1}),\qquad\Gamma_m=0\quad(m\ge n+M).
\end{equation}
Here $J_1$ belongs to the step $m\to m+1$, and $g\in E_n\subseteq E_m$. For $m\ge1$ let
\begin{equation}\label{eq:R}
\varPi_m=2^{m+6}(1+\max|g|)+3m\gamma_m ,
\end{equation}
where the maximum is taken over the finitely many $g$ in the tasks of the runs that start at a level $<m$. The second term has the effect that $\chi_m(y_m)=1$ for given $y\in Y$ and all large $m$, and the first one that the numbers $1/\varPi_m$ and $|g|/\varPi_m$ have small sums. Let
\[
\chi_m(z)=\min\bigl(1,\max\bigl(0,2-|(1-P_m)z|_m/\varPi_m\bigr)\bigr)\qquad(z\in H_m).
\]
So $\chi_m(z)=1$ if $|(1-P_m)z|_m\le\varPi_m$, and $\chi_m(z)=0$ if $|(1-P_m)z|_m\ge2\varPi_m$. Since $|(1-P_m)z|_m\le3|z|_m$ by~\eqref{eq:bounds}, the Lipschitz constant of $\chi_m$ for $|\cdot|_m$ is at most $3/\varPi_m$.

For a task of a run that starts at the level $n$ we define admissible maps $U_m:H_m\to\cP_{d_m}$, $m\ge n$, by $U_n=0$ and
\begin{equation}\label{eq:U}
U_{m+1}(z)=\chi_{m+1}(z)\,\Lambda_m[U_m(z_0),U_m(z_1)]+V_m(z)\qquad(z\in H_{m+1}),
\end{equation}
where $\Lambda_m$ is the map of Proposition~\ref{prop:step}\ref{st3} for the step $m\to m+1$, $V_m=0$ for $m\ge n+M$, and $V_m:H_{m+1}\to\cP_{d_{m+1}}$ for $n\le m<n+M$ is given by Lemma~\ref{lem:V} below. The first term in~\eqref{eq:U} is admissible, because $U_m(z_\nu)=U_m((1-P_m)z_\nu)=U_m(x_\nu(z))$ and $x_\nu(z)=x_\nu((1-P_{m+1})z)$, because the restriction of $\chi_{m+1}$ to $E_{m+1}$ has compact support, and because products of bounded Lipschitz maps are Lipschitz. Let $\fU_m$ be the set of the maps $U_m$ for all tasks of all runs that start at a level $\le m$. This is a finite set, which depends only on $\cS_0,\dots,\cS_m$ and on the steps between them. For $U_m\in\fU_m$ let
\begin{equation}\label{eq:Psi}
\Psi_m(z)=U_m(z)(t_m(1))\,(1-P_m)z\in E_m\qquad(z\in H_m).
\end{equation}
The polynomial $U_m(z)$ is evaluated at the operator $t_m(1)$ on $E_m$, and the operator obtained is applied to the vector $(1-P_m)z$.

\subsection{Reaching the second copy}
The next lemma is \cite[Lemma~3.8]{Tom26}, where it is taken from the draft \cite{LGa}. We repeat the proof.

\begin{lemma}\label{lem:inter}
Let $m\ge1$, let $\cR=\C[z]/(z^m)$ carry the norm $|\sum_{l<m}c_lz^l|=\sum_{l<m}|c_l|$, let $E$ be a finite-dimensional normed space, $Z:E\to\cR$ a linear map and $k,h\ge0$. Let $\Phi:E\to z^{h+2k}\cR$ be a Lipschitz map with compact support $\mathcal C$ such that $Z(x)\notin z^{k+1}\cR$ for all $x\in\mathcal C$. Then for every $\varepsilon>0$ there is a Lipschitz map $Q:E\to z^h\cR$ with compact support such that the map $x\mapsto Q(x)Z(x)-\Phi(x)$ is bounded by $\varepsilon$ and has Lipschitz constant at most $\varepsilon$.
\end{lemma}

\begin{proof}
If $h+2k\ge m$, then $\Phi=0$, and we take $Q=0$. So let $h+2k<m$. We use induction on $k$. Let $Z_l(x)$ be the coefficients of $Z(x)$, and write $Z=w+z^kv$ with $w(x)=\sum_{l<k}Z_l(x)z^l$ and $v(x)=\sum_{l\ge k}Z_l(x)z^{l-k}$. Write $\Phi=z^{h+2k}\Phi_0$ with a Lipschitz map $\Phi_0:E\to\cR$ that vanishes outside $\mathcal C$. If $x\in\mathcal C$ and $w(x)=0$, then $Z_k(x)\ne0$. By compactness there is $r_0>0$ with $|Z_k(x)|\ge r_0$ for all $x\in\mathcal C$ with $|w(x)|\le2r_0$. On the set $\mathcal C_0$ of these $x$ the element $v(x)$ is invertible in $\cR$, and $x\mapsto v(x)^{-2}$ is bounded and Lipschitz. For $0<r\le r_0$ let $\chi(x)=\min(1,\max(0,2-|w(x)|/r))$ and
\[
Q_1=\chi z^h\Phi_0v^{-2}(z^kv-w)\ \text{ on }\mathcal C_0,\qquad Q_1=0\ \text{ on }E\setminus\mathcal C_0 .
\]
On $\mathcal C_0$ we have
\[
Q_1Z=\chi z^h\Phi_0v^{-2}(z^{2k}v^2-w^2)=\chi\Phi-\chi w^2\cdot z^h\Phi_0v^{-2},
\]
and outside $\mathcal C_0$ both $Q_1Z$ and $\chi\Phi$ vanish. The restrictions of $Q_1$ and of $e_1=\chi w^2z^h\Phi_0v^{-2}$ to $\mathcal C_0$ are Lipschitz. Both maps vanish at the points of $\mathcal C_0$ that are limits of points outside $\mathcal C_0$, because there $\Phi_0=0$ or $|w|=2r_0$. If $x\in\mathcal C_0$ and $x'\notin\mathcal C_0$, there is such a point $x''$ on the segment from $x$ to $x'$. Hence $Q_1$ and $e_1$, extended by $0$, are Lipschitz on $E$ with the same constants as on $\mathcal C_0$. The map $\chi w^2$ is bounded by $c_1r^2$ and has Lipschitz constant at most $c_1r$, and $z^h\Phi_0v^{-2}$ is bounded and Lipschitz on $\mathcal C_0$, where the constants do not depend on $r$. So for small $r$ the map $e_1$ is bounded by $\varepsilon/2$ and has Lipschitz constant at most $\varepsilon/2$.

If $k=0$, then $w=0$ and $Q_1Z=\Phi$, and we are done. If $k\ge1$, the map $(1-\chi)\Phi$ takes values in $z^{h+2(k-1)}\cR$, and its support is contained in $\{x\in\mathcal C:|w(x)|\ge r\}$, where $Z(x)\notin z^k\cR$. By the induction hypothesis there is $Q_2$ for $(1-\chi)\Phi$ and $\varepsilon/2$. Then $Q=Q_1+Q_2$ has the required properties.
\end{proof}

\begin{lemma}\label{lem:V}
Let a task $(g,\mathsf r)$ of a run that starts at the level $n$ be given, and let $n\le m<n+M$. There is an admissible map $V_m:H_{m+1}\to\cP_{d_{m+1}}$ such that the map
\[
z\mapsto V_m(z)(t_{m+1}(1))(1-P_{m+1})z-\chi_{m+1}(z)\Gamma_m(z)
\]
is bounded by $2^{-m-2}$ and has Lipschitz constant at most $2^{-m-2}$, both for $\|\cdot\|$ and for $|\cdot|_{m+1}$.
\end{lemma}

\begin{proof}
Write $E'=E_{m+1}$, $t'=t_{m+1}$, $d'=d_{m+1}$ and $\cR=\C[z]/(z^{d'})$, and let $k_1$ be the number in Proposition~\ref{prop:step}\ref{st4} for the step $m\to m+1$. Since $t'(1)$ is cyclic, there is $f\in E'$ such that $q\mapsto q(t'(1))f$ is a bijection of $\cR$ onto $E'$. Define $Z:E'\to\cR$ and $\Phi:E'\to\cR$ by
\[
Z(u)(t'(1))f=u,\qquad\Phi(u)(t'(1))f=\chi_{m+1}(u)\Gamma_m(u)\qquad(u\in E').
\]
Then $Z$ is linear, and $\Phi$ is a Lipschitz map with compact support, since $u\mapsto\vartheta_m(u_0)$ is a seminorm. Its values lie in $z^{2k_1}\cR$, because $J_1g\in t'(1)^{2k_1}E'$. If $u$ is in the support of $\Phi$, then $\vartheta_m(u_0)\ge\mathsf r/2$, where $u_0$ is the member of $u$ with the number $0$. So $(1-P_n)(u_0)_{(1,\dots,1)}\ne0$, and by~\eqref{eq:Epart} and Lemma~\ref{lem:copies}(a) $x_0(u)=(1-P_m)u_0\ne0$. Hence $u\notin t'(1)^{k_1}E'$ and $Z(u)\notin z^{k_1}\cR$. By Lemma~\ref{lem:inter} with $k=k_1-1$ and $h=2$ there is a Lipschitz map $Q:E'\to z^2\cR$ with compact support such that $QZ-\Phi$ is bounded by a given number and has a given Lipschitz constant. For $z\in H_{m+1}$ let $V_m(z)\in\cP_{d'}$ be the polynomial of degree less than $d'$ that represents $Q((1-P_{m+1})z)$. All norms on $E'$ are equivalent, so $V_m$ has the required properties.
\end{proof}

\subsection{Lipschitz constants}
We can now formulate the condition on $\delta_m$. When $\cS_m$ and $\fU_m$ are known, let $\mathfrak b_m\ge1$ be a number such that
\[
|U(z)|\le\mathfrak b_m,\qquad|U(z)-U(z')|\le\mathfrak b_m|z-z'|_m\qquad(U\in\fU_m,\ z,z'\in H_m).
\]
The numbers $\varPi_{m+1}$ and $\varrho_m$ are also known, since $\gamma_{m+1}$ is given in advance. Let
\begin{equation}\label{eq:delta}
\delta_m=\frac{2^{-m-2}\varrho_m}{20\,\mathfrak b_m\varPi_{m+1}} .
\end{equation}

\begin{lemma}\label{lem:error}
Let $U_m$, $\Psi_m$, $m\ge n$, belong to a task of a run that starts at the level $n$. For a map $\Psi:H_m\to E_m$ let $\cD\Psi(z)=J_0\Psi(z_0)+J_1\Psi(z_1)$, $z\in H_{m+1}$. For $m\ge n$ there is a map $\cE_m:H_{m+1}\to E_{m+1}$ with
\begin{equation}\label{eq:recPsi}
\Psi_{m+1}=\chi_{m+1}(\cD\Psi_m+\Gamma_m)+\cE_m
\end{equation}
such that $|\cE_m(z)|_{m+1}\le2^{-m}$ and $\|\cE_m(z)\|\le2^{-m}(1+\|z\|)$ for all $z$, and $\cE_m$ has Lipschitz constant at most $2^{-m}$ for $|\cdot|_{m+1}$.
\end{lemma}

\begin{proof}
For $q_0,q_1\in\cP_{d_m}$ let $\sE[q_0,q_1]$ be the value at $s=1$ of the path in Proposition~\ref{prop:step}\ref{st3} for the step $m\to m+1$. It depends linearly on $(q_0,q_1)$, and its norms $\|\cdot\|$ and $\|\cdot\|_{G_{m+1}}$ are at most $\delta_m\max(|q_0|,|q_1|)$. Since $\hat s=1$ for $s=1$, and since $x_\nu(z)=(1-P_m)z_\nu$, we have $J_\nu U_m(z_\nu)(t_m(1))x_\nu(z)=J_\nu\Psi_m(z_\nu)$. So~\eqref{eq:U} gives~\eqref{eq:recPsi} with
\[
\cE_m(z)=\chi_{m+1}(z)\,\sE[U_m(z_0),U_m(z_1)]z+\bigl(V_m(z)(t_{m+1}(1))(1-P_{m+1})z-\chi_{m+1}(z)\Gamma_m(z)\bigr).
\]
The second term is estimated in Lemma~\ref{lem:V}, or it is $0$. Let $\cE'(z)$ be the first term. We have $\|\cE'(z)\|\le\delta_m\mathfrak b_m\|z\|$. The operators $\sE[q_0,q_1]$ vanish on $r_{m+1}$, and $|\sE[q_0,q_1]z|_{m+1}\le\delta_m\max|q_\nu|\,|z|_{m+1}$. If $\chi_{m+1}(z)\ne0$, then $|(1-P_{m+1})z|_{m+1}\le2\varPi_{m+1}$, and hence $|\cE'(z)|_{m+1}\le2\delta_m\mathfrak b_m\varPi_{m+1}$. Let $z,z'\in H_{m+1}$ and $\mathsf d=z-z'$. If $\chi_{m+1}(z)=\chi_{m+1}(z')=0$, then $\cE'(z)=\cE'(z')$. Otherwise we may assume that $\chi_{m+1}(z)\ne0$. With $\mathbf U(z)=(U_m(z_0),U_m(z_1))$ we have
\[
\cE'(z)-\cE'(z')=(\chi_{m+1}(z)-\chi_{m+1}(z'))\sE[\mathbf U(z)]z+\chi_{m+1}(z')\bigl(\sE[\mathbf U(z)-\mathbf U(z')]z+\sE[\mathbf U(z')]\mathsf d\bigr).
\]
By~\eqref{eq:mean} $|\mathsf d_\nu|_m\le2\omega_m(\nu)^{-1/p}|\mathsf d|_{m+1}\le4\varrho_m^{-1}|\mathsf d|_{m+1}$, where for $p=\infty$ the factor $\omega_m(\nu)^{-1/p}$ is to be read as $1$. So the norm $|\cdot|_{m+1}$ of this difference is at most
\[
\delta_m\mathfrak b_m\Bigl(\frac3{\varPi_{m+1}}\cdot2\varPi_{m+1}+\frac4{\varrho_m}\cdot2\varPi_{m+1}+3\Bigr)|\mathsf d|_{m+1}\le\frac{17\,\delta_m\mathfrak b_m\varPi_{m+1}}{\varrho_m}|\mathsf d|_{m+1}\le2^{-m-2}|\mathsf d|_{m+1}.
\]
The other estimates follow in the same way from~\eqref{eq:delta}.
\end{proof}

\begin{lemma}\label{lem:Lip}
For a task $(g,\mathsf r)$ of a run that starts at the level $n$, all maps $\Psi_m$, $m\ge n$, have Lipschitz constant at most $\mathsf L_*=300(|g|/\mathsf r+1)$ for the norm $|\cdot|_m$.
\end{lemma}

\begin{proof}
For $\Psi:H_m\to E_m$ let $\Lip\Psi$ and $\sup|\Psi|$ be its Lipschitz constant and its supremum with respect to $|\cdot|_m$. By~\eqref{eq:pure} and~\eqref{eq:mean}
\[
\sup|\cD\Psi|\le\sup|\Psi|,\qquad\Lip\cD\Psi\le(1+\varepsilon_m)\Lip\Psi .
\]
Let $\Psi'_n=0$, $\Psi'_{m+1}=\chi_{m+1}(\cD\Psi'_m+\Gamma_m)$ and $\Psi''_m=\Psi_m-\Psi'_m$. By~\eqref{eq:recPsi} $\Psi''_{m+1}=\chi_{m+1}\cD\Psi''_m+\cE_m$. So $\sup|\Psi''_m|\le\sum_l2^{-l}\le2$ and
\[
\Lip\Psi''_{m+1}\le(1+\varepsilon_m)\Lip\Psi''_m+\frac{3\cdot2}{\varPi_{m+1}}+2^{-m}\le(1+\varepsilon_m)\Lip\Psi''_m+2^{-m+1},
\]
and therefore $\Lip\Psi''_m\le\prod_j(1+\varepsilon_j)\cdot4\le8$ for all $m$.

Now let $n\le m\le n+M$. For $w=(w_{m-1},\dots,w_n)\in\{0,1\}^{m-n}$ and $n\le l<m$ let $w|l=(w_{m-1},\dots,w_{l+1})$. The members of $J_0v_0+J_1v_1$ are $v_0$ and $v_1$, and $g_w=g$ for all words $w$, since $g\in E_n$. By induction on $m$ we get for $z\in H_m$
\begin{equation}\label{eq:formula}
\Psi'_m(z)_w=\frac1M\sum_{l:\,w_l=1}X_l(z,w)\,\sigma_l\bigl(z_{(w|l,0)}\bigr)\,g,\qquad X_l(z,w)=\prod_{j=l}^{m-1}\chi_{j+1}(z_{w|j}),
\end{equation}
where $z_{w|j}\in H_{j+1}$ and $z_{(w|l,0)}\in H_l$; indeed $\Psi'_{m+1}(z)=\chi_{m+1}(z)\bigl(J_0\Psi'_m(z_0)+J_1(\Psi'_m(z_1)+\frac1M\sigma_m(z_0)g)\bigr)$. Let $\mathcal L_n=E_n$ and $\mathcal L_{m+1}=J_0\mathcal L_m+J_1\mathcal L_m\subseteq E_{m+1}$. Then $E_n\subseteq\mathcal L_m$, because $x=J_0x+J_1x$ for $x\in E_m$, and all values of $\Psi'_m$ lie in $\mathcal L_m$. By~\eqref{eq:pure} and induction on $m$
\begin{equation}\label{eq:energy}
|v|_m=\Bigl(\sum_{w\in\{0,1\}^{m-n}}\omega(w)\,|v_w|_n^p\Bigr)^{1/p}\qquad(v\in\mathcal L_m).
\end{equation}
We apply this to $v=\Psi'_m(z)$ and to differences of such vectors. In particular $\sup|\Psi'_m|\le|g|$ by~\eqref{eq:formula}. Let $z,z'\in H_m$ and $\mathsf d=z-z'$. For $u,u'\in H_l$ we have
\[
|\sigma_l(u)-\sigma_l(u')|\le\tfrac2{\mathsf r}\bigl|(1-P_n)(u-u')_{(1,\dots,1)}\bigr|_n\le\tfrac6{\mathsf r}\bigl|(u-u')_{(1,\dots,1)}\bigr|_n .
\]
All factors in~\eqref{eq:formula} lie in $[0,1]$. So $|\Psi'_m(z)_w-\Psi'_m(z')_w|_n\le\mathsf s_1(w)+\mathsf s_2(w)$ with
\[
\mathsf s_1(w)=\frac{6|g|}{\mathsf rM}\sum_{l:\,w_l=1}\bigl|\mathsf d_{(w|l,0,1,\dots,1)}\bigr|_n,\qquad
\mathsf s_2(w)=|g|\sum_{j=n}^{m-1}\frac3{\varPi_{j+1}}|\mathsf d_{w|j}|_{j+1}.
\]

\emph{The case $p<\infty$.} We regard $\omega$ as a probability measure on $\{0,1\}^{m-n}$ and estimate the norms of $\mathsf s_1$ and $\mathsf s_2$ in $L^p(\omega)$. The sum in $\mathsf s_1$ has at most $M$ terms. By convexity, and since for fixed $l$ the sum over the letters $w_{l-1},\dots,w_n$ of the weights is $1$,
\[
\|\mathsf s_1\|^p\le\Bigl(\frac{6|g|}{\mathsf r}\Bigr)^p\frac1M\sum_{l=n}^{m-1}\ \sum_{v\in\{0,1\}^{m-1-l}}\omega(v)\,\omega_l(1)\,\bigl|\mathsf d_{(v,0,1,\dots,1)}\bigr|_n^p .
\]
All weights $\omega_l$, $n\le l<n+M$, are equal. The word $(v,0,1,\dots,1)$ has the weight $\omega(v)\omega_n(0)\omega_n(1)^{l-n}$, and for different pairs $(l,v)$ these words are different. By~\eqref{eq:run} $M\omega_n(0)\ge(1+\varrho^p)^{-1}\ge\frac12$ and $\omega_n(1)^{-M}=(1+\varrho^p)^M\le e^2$. So~\eqref{eq:words} gives $\|\mathsf s_1\|^p\le(6|g|/\mathsf r)^p\cdot2e^2\cdot(2|\mathsf d|_m)^p$ and $\|\mathsf s_1\|\le12\cdot2e^2|g||\mathsf d|_m/\mathsf r\le180|g||\mathsf d|_m/\mathsf r$. By Minkowski's inequality and~\eqref{eq:words} $\|\mathsf s_2\|\le|g|\sum_j\frac6{\varPi_{j+1}}|\mathsf d|_m\le|\mathsf d|_m$.

\emph{The case $p=\infty$.} By~\eqref{eq:words} $|\mathsf d_w|_l\le2|\mathsf d|_m$ for all words. So $\mathsf s_1\le12|g||\mathsf d|_m/\mathsf r$ and $\mathsf s_2\le|\mathsf d|_m$.

In both cases $\Lip\Psi'_m\le180|g|/\mathsf r+1$ for $n\le m\le n+M$. For $m\ge n+M$ we have $\Psi'_{m+1}=\chi_{m+1}\cD\Psi'_m$ and $\Lip\Psi'_{m+1}\le(1+\varepsilon_m)\Lip\Psi'_m+3|g|/\varPi_{m+1}$, where $3|g|/\varPi_{m+1}\le2^{-m-5}$. Since $\prod_j(1+\varepsilon_j)\le e^{1/8}\le\frac65$, we obtain $\Lip\Psi'_m\le\frac65(180|g|/\mathsf r+2)$ for all $m\ge n$. Together with $\Lip\Psi''_m\le8$ this proves the lemma.
\end{proof}

\subsection{Approximation by polynomials in \texorpdfstring{$T$}{T}}\label{ss:poly}
For $q\in\cP_{d_m}$ and $k\ge1$ let $\tilde q(z)=q(z)(1-z^{d_m})^k$. The values $U(z)$, $U\in\fU_m$, $z\in H_m$, form a bounded subset of $\cP_{d_m}$. We can choose $k=k(m)$ so large that
\begin{equation}\label{eq:kill}
\int_0^1|\tilde q'(u)|\,du\le2^{-m}\qquad\text{for all these }q .
\end{equation}
Indeed, there is a constant $c_1$ with $|q(u)|\le c_1u^2$ and $|q'(u)|\le c_1u$ on $[0,1]$ for all these $q$. So the integral is at most $c_1\int_0^1u(1-u^{d_m})^k\,du+c_1\int_0^1u^2\,d\bigl(-(1-u^{d_m})^k\bigr)$, and both terms tend to $0$ as $k\to\infty$. The set $\fQ_m$ contains all these polynomials $\tilde q$. We have $\tilde q(1)=0$, and since $t_m(s)^{d_m}=0$, \eqref{eq:split} gives
\begin{equation}\label{eq:tildeq}
\tilde q(F_m(s))=\tilde q(\lambda_m(s))P_m+q(t_m(s))(1-P_m),\qquad\tilde q(F_m(1))=q(t_m(1))(1-P_m).
\end{equation}

\begin{lemma}\label{lem:approx}
Let $U_m,\Psi_m$, $m\ge n$, belong to a task of a run that starts at the level $n$, and let $y\in Y$. There are polynomials $q_{(m)}$, $m\ge n$, with $q_{(m)}(0)=0$ and $\|q_{(m)}(T)y-\Psi_m(y_m)\|\to0$ as $m\to\infty$.
\end{lemma}

\begin{proof}
Let
\[
\mathfrak a_m=\int_0^1\sup_{z\in H_m}\Bigl\|\frac d{ds}\bigl(U_m(z)(t_m(s))(1-P_m)\bigr)\Bigr\|_{G_m}ds .
\]
Since $U_m(z)$ runs through a bounded set of polynomials, the integrand is bounded, and it is continuous except at finitely many points. We show that $\sup_m\mathfrak a_m<\infty$. Let $m\ge n+M$. Then $V_m=0$. By Proposition~\ref{prop:step}\ref{st3} the derivative of $\Lambda_m[U_m(z_0),U_m(z_1)](t_{m+1}(s))(1-P_{m+1})$ differs from that of $\sum_\nu J_\nu U_m(z_\nu)(t_m(\hat s))x_\nu$ in the norm $\|\cdot\|_{G_{m+1}}$ by at most $\mathfrak b_m\psi(s)$, where $\int\psi\le\delta_m$. For operators $A_0,A_1$ on $E_m$, Lemma~\ref{lem:copies}(a)--(c) gives for $u\in H_{m+1}$
\[
\begin{aligned}
\Bigl\|G_{m+1}\sum_\nu J_\nu A_\nu x_\nu(u)\Bigr\|&=\bigl\|\bigl(\varrho_m\|G_mA_0(1-P_m)u_0\|,\|G_mA_1(1-P_m)u_1\|\bigr)\bigr\|_p\\
&\le(1+\varepsilon_m)\max_\nu\|A_\nu(1-P_m)\|_{G_m}\|G_{m+1}u\| .
\end{aligned}
\]
Since $\hat s=\max(0,2s-1)$ is constant on $[0,\frac12]$ and has the derivative $2$ on $[\frac12,1]$, it follows that $\mathfrak a_{m+1}\le(1+\varepsilon_m)\mathfrak a_m+\mathfrak b_m\delta_m\le(1+\varepsilon_m)\mathfrak a_m+2^{-m}$. So $\mathfrak a=\sup_{m\ge n}\mathfrak a_m<\infty$.

Let $q=U_m(y_m)$ and let $q_{(m)}=\tilde q\in\fQ_m$ be the corresponding polynomial. By~\eqref{eq:tildeq} $\tilde q(F_m(1))y_m=\Psi_m(y_m)$. The function $\lambda_m$ is nondecreasing with $\lambda_m(0)=0$ and $\lambda_m(1)=1$. So the first equation in~\eqref{eq:tildeq} and~\eqref{eq:kill} give $\var_{G_m}\tilde q(F_m)\le2\cdot2^{-m}+\mathfrak a$. Lemma~\ref{lem:T}(b) and~(c) yield
\[
\|\tilde q(T)y-\Psi_m(y_m)\|\le\|\tilde q(T)y_m-\tilde q(F_m(1))y_m\|+\|\tilde q(T)(y-y_m)\|\le2^{-m}\|y\|+(3\mathfrak a+7\cdot2^{-m})\|y-y_m\| ,
\]
and this tends to $0$.
\end{proof}

\section{End of the proof}\label{sec:end}

\begin{lemma}\label{lem:late}
Let $y\in Y$, $y\ne0$. There are $\mathsf r_y>0$ and $n_y$ with $|(1-P_n)y_n|_n\ge\mathsf r_y$ for all $n\ge n_y$.
\end{lemma}

\begin{proof}
For $n\ge0$ we regard $y_{n+1}$ as an element $z$ of $H_{n+1}=H_n\otimes\C^{K_n}$. Then $z_1=y_n$, and $z-z_1=y_{n+1}-y_n$. Since $(1-P_n)y_n\to y$ by Lemma~\ref{lem:T}(d), there are arbitrarily large levels $l$ at which a run starts and for which $\|(1-P_l)y_l\|\ge\frac12\|y\|$. Fix such a level $l\ge10$.

\emph{The case $p=\infty$.} For $n\ge l$ we have $(y_n)_{(1,\dots,1)}=y_l$, where the word has the length $n-l$. By~\eqref{eq:Epart}, \eqref{eq:bounds} and~\eqref{eq:words}
\[
|(1-P_l)y_l|_l=\bigl|(1-P_l)\bigl((1-P_n)y_n\bigr)_{(1,\dots,1)}\bigr|_l\le3\cdot2\,|(1-P_n)y_n|_n .
\]
The left side is positive and does not depend on $n$.

\emph{The case $p<\infty$.} For $n\ge l$ and $u\in H_n$ let $A_n(u)=\sum_{w\in\{0,1\}^{n-l}}\omega(w)u_w\in H_l$. By convexity and~\eqref{eq:words} $|A_n(u)|_l\le2|u|_n$, and by~\eqref{eq:Epart} $(1-P_l)A_n(u)=(1-P_l)A_n((1-P_n)u)$. For $z\in H_{n+1}$ we have $A_{n+1}(z)=A_n(\omega_n(0)z_0+\omega_n(1)z_1)=A_n(z_1)+\omega_n(0)A_n(z_0-z_1)$. For $z=y_{n+1}$ this gives, with~\eqref{eq:diff},
\[
\bigl|(1-P_l)(A_{n+1}(y_{n+1})-A_n(y_n))\bigr|_l\le3\cdot2\,\omega_n(0)|x_0(z)-x_1(z)|_n\le\frac{24\,\omega_n(0)}{\kappa_nC_n}\|y_{n+1}-y_n\| .
\]
Let a run with the parameters $\kappa,\varrho,M$ start at the level $n'\ge l$. The vectors $y_{n+1}-y_n$ have disjoint supports. So H\"older's inequality, $\omega_n(0)\le\varrho^p$ and $M\le2\varrho^{-p}$ give
\[
\sum_{n=n'}^{n'+M-1}\frac{\omega_n(0)}{\kappa C_n}\|y_{n+1}-y_n\|\le\frac{\varrho^p}{\kappa C_{n'}}M^{1/p'}\|y\|\le\frac{2\varrho}{\kappa C_{n'}}\|y\|\le\frac{2^{1-n'}}{\gamma_{n'}C_{n'}}\|y\|\le\frac{2^{1-n'}}{\gamma_lC_l}\|y\| .
\]
The sum of the numbers $2^{1-n'}$ over all runs that start at a level $n'\ge l$ is at most $2^{2-l}$. Hence for all $n\ge l$
\[
|(1-P_l)A_n(y_n)|_l\ge|(1-P_l)y_l|_l-\frac{24\cdot2^{2-l}}{\gamma_lC_l}\|y\|\ge\frac{\|y\|}{2\gamma_lC_l}-\frac{\|y\|}{4\gamma_lC_l}=\frac{\|y\|}{4\gamma_lC_l}
\]
by~\eqref{eq:compare} and since $l\ge10$. The left side is at most $3\cdot2\,|(1-P_n)y_n|_n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The set $\Omega$ is countable and infinite, so $Y$ is one of the spaces in the theorem, and every such space occurs. By Lemma~\ref{lem:T}(a) $T$ is a bounded operator with a strictly positive matrix.

\emph{Invariant subspaces.} Let $y\in Y$, $y\ne0$, and let $\mathcal N$ be the closed linear span of the vectors $T^ky$, $k\ge1$. We show that $\mathcal N=Y$. By Lemma~\ref{lem:T}(d) it suffices to show that $g\in\mathcal N$ for all elements $g$ of the fixed bases of the spaces $E_j$. Let $\mathsf r_y$ be as in Lemma~\ref{lem:late}, and choose $\mathsf r\in\{1,\frac12,\frac13,\dots\}$ with $2\mathsf r\le\mathsf r_y$. For all sufficiently large levels $n$ at which a run starts, $(g,\mathsf r)$ is a task of this run. Let $n$ be such a level with $n\ge\max(n_y,\|y\|)$, let $\kappa,\varrho,M$ be the parameters of the run, and let $U_m$ and $\Psi_m$, $m\ge n$, be as in Section~\ref{sec:write}. For $m\ge n$ let $z=y_{m+1}\in H_{m+1}$. Then $z_1=y_m$. By~\eqref{eq:compare} and~\eqref{eq:bounds} $|(1-P_{m+1})z|_{m+1}\le3\gamma_{m+1}\|y\|\le\varPi_{m+1}$, so $\chi_{m+1}(z)=1$, and by~\eqref{eq:recPsi}
\begin{equation}\label{eq:tele}
\Psi_{m+1}(y_{m+1})-\Psi_m(y_m)=\bigl(J_0\Psi_m(z_0)+J_1\Psi_m(z_1)-\Psi_m(z_1)\bigr)+\Gamma_m(y_{m+1})+\cE_m(y_{m+1}).
\end{equation}
Since $\Psi_m(z_\nu)=\Psi_m(x_\nu(z))$, the first term on the right side is by~\eqref{eq:pure} supported in $\Omega_{m+1}\setminus\Omega_m$, and by Lemma~\ref{lem:Lip} and~\eqref{eq:diff} its norm is
\[
\kappa_mC_m|\Psi_m(x_0(z))-\Psi_m(x_1(z))|_m\le\mathsf L_*\kappa_mC_m|x_0(z)-x_1(z)|_m\le4\mathsf L_*\|y_{m+1}-y_m\| .
\]
So the sum of these terms over all $m\ge n$ converges in $Y$, also for $p=\infty$, because $y\in c_0(\Omega)$ in this case, and its norm is at most $4\mathsf L_*\|y-y_n\|$. For $n\le m<n+M$ we have $\Gamma_m(y_{m+1})=\frac1M\sigma_m(z_0)(g-J_0g)$, where $J_0g=g-J_1g$ is by~\eqref{eq:pure}, for $v_0=g$ and $v_1=0$, supported in $\Omega_{m+1}\setminus\Omega_m$ and has the norm $\kappa C_m|g|$. By~\eqref{eq:run} the norm of the sum of the vectors $\frac1M\sigma_m(z_0)J_0g$ is at most $M^{1/p-1}\kappa e^2C_n|g|\le e^22^{-n}|g|$ if $p<\infty$, and at most $M^{-1}|g|=2^{-n}|g|$ if $p=\infty$. Finally $\|\cE_m(y_{m+1})\|\le2^{-m}(1+\|y\|)$. Therefore the limit $g_n=\lim_{m\to\infty}\Psi_m(y_m)$ exists, and
\[
\|g_n-g\|\le(1-\bar\sigma_n)\|g\|+4\mathsf L_*\|y-y_n\|+e^22^{-n}|g|+2^{1-n}(1+\|y\|)
\]
with $\bar\sigma_n=\frac1M\sum_{m=n}^{n+M-1}\sigma_m\bigl((y_{m+1})_0\bigr)$.
By Lemma~\ref{lem:approx} $g_n\in\mathcal N$. The number $\mathsf L_*=300(|g|/\mathsf r+1)$ does not depend on $n$. So it remains to show that $\bar\sigma_n\to1$ as $n\to\infty$ through the levels at which a run starts; then $g=\lim g_n\in\mathcal N$.

Let $n\le m<n+M$ and $z=y_{m+1}$. We have $(z_1)_{(1,\dots,1)}=(y_m)_{(1,\dots,1)}=y_n$. So~\eqref{eq:Epart} gives
\[
\vartheta_m(z_0)\ge|(1-P_n)y_n|_n-\bigl|(1-P_n)\bigl(x_0(z)-x_1(z)\bigr)_{(1,\dots,1)}\bigr|_n\ge\mathsf r_y-3\cdot2\,\omega_n(1)^{-(m-n)/p}|x_0(z)-x_1(z)|_m
\]
by~\eqref{eq:words}, where for $p=\infty$ the factor $\omega_n(1)^{-(m-n)/p}$ is to be read as $1$. By~\eqref{eq:run} this factor is at most $e^2$, and by~\eqref{eq:diff} $|x_0(z)-x_1(z)|_m\le4\|y_{m+1}-y_m\|/\kappa$. So if $\sigma_m(z_0)<1$, that is, $\vartheta_m(z_0)<\mathsf r\le\mathsf r_y/2$, then $\|y_{m+1}-y_m\|\ge\kappa\mathsf r/c_2$ with $c_2=24e^2$. If $p=\infty$, then $\kappa=1$ and $\|y_{m+1}-y_m\|\le\|y-y_n\|\to0$, so $\bar\sigma_n=1$ for all large $n$. If $p<\infty$, the number of these $m$ is at most $(c_2\|y-y_n\|/(\kappa\mathsf r))^p$, and since $\frac1M\le\varrho^p$,
\[
1-\bar\sigma_n\le\Bigl(\frac{c_2\varrho\|y-y_n\|}{\kappa\mathsf r}\Bigr)^p\le\Bigl(\frac{c_22^{-n}\|y-y_n\|}{\mathsf r}\Bigr)^p\longrightarrow0 .
\]
Hence $\mathcal N=Y$. If $\mathcal N'\ne\{0\}$ is a closed invariant subspace of $T$ and $y\in\mathcal N'\setminus\{0\}$, then $Y=\mathcal N\subseteq\mathcal N'$.

\emph{The spectrum.} For $n\ge0$ let $\Delta_n$ be the compact set of all $\zeta\in\C$ with $|\zeta|\le2$ whose distance from $[0,1]$ is at least $\frac1{n+1}$. Let $\zeta\in\Delta_n$. There is $w\in\C$ with $\theta=\max_{0\le u\le1}|u-w|/|\zeta-w|<1$, since $[0,1]$ is contained in a disc that does not contain $\zeta$. For large $k$ the polynomial
\[
q_\zeta(z)=\Bigl(\frac z\zeta\Bigr)^{d_n}\Bigl(\frac{z-w}{\zeta-w}\Bigr)^k
\]
satisfies $q_\zeta(0)=0$, $q_\zeta(\zeta)=1$, $|q_\zeta(1)|\le\frac1{32}$ and $\int_0^1|q'_\zeta(u)|\,du\le\frac1{32}$, because $q_\zeta$ and $q'_\zeta$ are of the order $k\theta^k$ on $[0,1]$. Since $\Delta_n$ is compact, there are finitely many of these polynomials such that $|q|>\frac34$ holds at every point of $\Delta_n$ for one of them. We include them in $\fQ_n$. For these $q$ we have $q(F_n(s))=q(\lambda_n(s))P_n$ by~\eqref{eq:split}, since $t_n(s)^{d_n}=0$. So $\|q(F_n(1))\|\le\frac3{32}$ and $\var_{G_n}q(F_n)\le\frac2{32}$, and by Lemma~\ref{lem:T}(b) and~(c)
\[
\|q(T)y\|\le\|q(T)y_n\|+\|q(T)(y-y_n)\|\le\bigl(\tfrac3{32}+\tfrac6{32}+2\cdot2^{-n}\bigr)\|y\|\le\tfrac12\|y\|\qquad(y\in Y,\ n\ge4).
\]
So the spectrum of $q(T)$ is contained in the disc of radius $\frac12$, and $\sigma(T)\cap\Delta_n=\emptyset$ for $n\ge4$. As $\|T\|\le2$, we get $\sigma(T)\subseteq[0,1]$.  For all $n$ the last vector $f$ of the basis of $E_n$ in~\ref{S3} satisfies $F_n(1)f=0$ and $\|Tf\|\le2\varepsilon_n\|f\|$, and $\|Tr_n-r_n\|\le2\varepsilon_n\|r_n\|$. So $0,1\in\sigma(T)$. Finally $\sigma(T)$ is connected, since otherwise the range of a Riesz projection of $T$ would be a nontrivial closed invariant subspace. Hence $\sigma(T)=[0,1]$. In particular $\|T\|\ge1$, and with Lemma~\ref{lem:T}(a) this proves the statements about the norm.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:markov}]
(a) Let $T$ be the operator on $\ell^p(\Omega)$ constructed above, and let $h$ be the function defined in Subsection~\ref{ss:rec}. We identify $\Omega$ with $\mathbb N$ by means of a bijection and put $\mathsf P(i,j)=h(i)^{-1}T_{ij}h(j)$ and $m(\{i\})=h(i)^p$. By Lemma~\ref{lem:h} we have $\sum_j\mathsf P(i,j)=1$ for all $i$, and
\[
\sum_im(\{i\})\mathsf P(i,j)=h(j)\sum_ih(i)^{p-1}T_{ij}=h(j)^p=m(\{j\})
\]
for all $j$. The map $f\mapsto hf$ is an isometry of $L^p(\mathbb N,m)$ onto $\ell^p(\mathbb N)$. Since $T$ is positive and bounded on $\ell^p(\mathbb N)$, the series for $(\mathsf Pf)(i)$ converges absolutely for $f\in L^p(\mathbb N,m)$, and $h\cdot\mathsf Pf=T(hf)$. So the assertions about $\mathsf P$ follow from the properties of $T$ that have been proved above.

(b) Let $T$ be the operator on $c_0(\Omega)$ constructed above, and identify $\Omega$ with $\mathbb N$ again. By Lemma~\ref{lem:h} with $h=1$ the strictly positive numbers $\mathsf P(i,j)=T_{ij}$ have the row sums $1$. So $\mathsf P=T$ has the required properties.
\end{proof}

\section{Questions}\label{sec:questions}

\begin{question}
Is there a matrix with nonnegative entries that defines a bounded operator without nontrivial closed invariant subspaces on each of the spaces $\ell^p$, $1\le p<\infty$, and $c_0$? Without the condition on the entries there are such matrices \cite{LGD26,Tom26}. The matrix constructed here depends on $p$.
\end{question}

\begin{question}
Let $T$ be a positive operator on $\ell^p$, $1\le p<\infty$, without nontrivial closed invariant subspaces. Its spectrum is a connected compact set that is symmetric with respect to the real axis and contains the spectral radius $r(T)$, and $r(T)>0$ by \cite{AAB93}. By a theorem of Dobrick on positive operators on complex Banach lattices, contained in a preprint of October 2026 \cite{Dob26}, the spectrum contains with a number $r(T)e^{i\theta}$, $\theta\in\R$, all numbers $r(T)e^{ik\theta}$, $k\in\mathbb Z$. Which compact sets occur?
\end{question}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full
responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}